\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{hyperref}

\hypersetup{
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}
\ifdefined
\else
  \AtBeginDocument{%
  }
\fi

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Env}{\operatorname{Env}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\ag}{\operatorname{agree}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\bfy}{\mathbf{y}}

\title{\bfseries Beyond 70 Bits: Concrete Reed--Solomon\\Proximity Gaps over KoalaBear}
\author{Jonas Hertner\\[2pt]\small\texttt{jonashertner@pm.me}}
\date{15~December 2026}

\begin{document}
\maketitle

\begin{abstract}
Hash-based proof systems over $31$-bit fields batch multiple Reed--Solomon proximity tests by folding committed words with random extension-field challenges. On the half-rate $\mathrm{KoalaBear}^6$ benchmark ($Q = 2^{31} - 2^{24} + 1$, block length $n = 2^{18}$, dimension $K = 2^{17}$, field $F = \F_{Q^6}$), zero-extra-sample $128$-bit combination soundness requires the sum of the scalar list bound $L_T$ and the affine-pair count $M_T$ to stay below $\lfloor Q^6 / 2^{128} \rfloor = 274{,}980{,}728{,}111{,}395{,}087$. A long-standing concrete target is to clear this cutoff at $70$-bit query soundness, $128\log_2(n/T) \ge 70$ ($e = n - T = 82{,}707$ errors, nearly $6{,}000$ errors past the Johnson radius).

Relative to the modular algebraic-geometric interface stated in Appendix~\ref{app:prereqs}, we establish unconditional bounds on $L_T + M_T$ with zero unpriced residual classes across all three benchmark thresholds: at $e = 82{,}707$ ($T = 179{,}437$, score in $[70.000, 70.001)$~bits), $L_T + M_T \le 274{,}766{,}246{,}960{,}312{,}567$; at $e = 82{,}706 = \lfloor 230n/729 \rfloor$ ($T = 179{,}438$, $[69.999, 70.000)$~bits), $L_T + M_T \le 274{,}776{,}621{,}822{,}036{,}472$; and at $e = 82{,}844$ ($T = 179{,}300$, $[70.141, 70.142)$~bits), $L_T + M_T \le 272{,}391{,}976{,}463{,}937{,}342$ (margin $2.589 \times 10^{15}$). The proof rests on six geometric ideas: a decoupled two-donor cascade with a floor-before-Frobenius degree bound; a four-cap clipped jet polytope preserving derivative weight through mixed volumes and static recurrences; a branchwise inseparable contact theorem paired with a word-adapted shifted basis; a sharp local contact law for index-$2$ differential equations; reverse cofactor assignment at Stage~$1$; and a height dichotomy using tangent uniqueness at low height. All finite integer certificates and small-characteristic controls are independently replayed in exact integer arithmetic by a companion C++17 and Python~3 verifier, and a zero-dependency Lean~4.36.0 module (\texttt{Koala7014Cert.lean}) machine-checks the ledger assembly, exact $128{,}000$-query score intervals, five-band completeness, four-cap mixed-volume nonnegativity, and core algebraic steps of the cascade and contact lemmas.
\end{abstract}

\section{Introduction}
\label{sec:intro}

In FRI~\cite{BBHR18}, DEEP-FRI~\cite{BGKS20}, STIR~\cite{ACFY24}, and WHIR~\cite{ACFY25}, a verifier tests whether several committed words $w_0, \dots, w_{m-1} : \cD \to F$ admit a common low-degree polynomial fit on a large subset of $\cD$. Checking each word separately multiplies communication and verifier work. Instead, the verifier samples random scalars in $F$, folds the words into one combined word, and runs a single proximity test.

This folding step creates a concrete two-sided budget. First, the combination error (the probability that a random linear or affine combination lies $T$-close to a Reed--Solomon codeword even though the input words share no common $T$-agreement set) is bounded by $(L_T + M_T)/|F|$, where $L_T$ is the maximum scalar list size and $M_T$ is the maximum number of passing affine shifts $z \in F$ for a single pair $(w_0, w_1)$ without common $T$-agreement~\cite{Her26}. Second, each query in the subsequent query phase rejects a word at relative distance $\delta = e/n = (n - T)/n$ with probability at least $\delta$, so $128$ queries yield $128\log_2(n/T)$~bits of query soundness. Pushing $e$ higher directly reduces the number of queries, Merkle paths, and proof bytes required for a fixed provable security target.

On the degree-$6$ extension $F = \F_{Q^6}$ of the $31$-bit KoalaBear prime $Q = 2^{31} - 2^{24} + 1 = 2{,}130{,}706{,}433$, the field size is $Q^6 \approx 2^{185.9321}$. Achieving $128$-bit combination soundness with zero extra out-of-domain samples requires
\[
  L_T + M_T \le P_{\mathrm{odd}} := \left\lfloor \frac{Q^6}{2^{128}} \right\rfloor = 274{,}980{,}728{,}111{,}395{,}087 \approx 2.750 \times 10^{17}.
\]
Take the half-rate code of block length $n = 2^{18} = 262{,}144$ and dimension $K = 2^{17} = 131{,}072$ ($b = K - 1 = 131{,}071$) on the multiplicative subgroup $\cD \subset \F_Q^*$ of order $n$. Classical Johnson and Guruswami--Sudan bounds~\cite{Joh62,GS99,BCIKS23} reach $e \approx 76{,}780$ ($64.0$~bits at $128$ queries). Elementary order-$1$ jet elimination with Sylvester resultants~\cite{Her26} clears the Johnson bound to $e = 77{,}459$ ($64.6$~bits), with full Lean~4.36.0 machine verification. Asymptotic capacity theorems~\cite{BCPZZ26,Jer26,HKS26} approach $\delta = 1/2$ in sufficiently large fields, yet their concrete polynomial factors remain far above $P_{\mathrm{odd}}$ at $n = 2^{18}$. Reaching $70$~bits ($e = 82{,}707$, $\delta \approx 0.3155$) requires bridging nearly $6{,}000$ additional errors while keeping $L_T + M_T$ below $2.750 \times 10^{17}$.

\subsection{Main Theorem}

For a pair of words $w_0, w_1 : \cD \to F$, let $M_T(w_0, w_1)$ count the distinct finite shifts $z \in F$ for which there exist a polynomial $f_z \in F[X]$ of degree at most $b$ and a subset $I_z \subseteq \cD$ of size $|I_z| \ge T$ such that $f_z(x) = w_0(x) + z w_1(x)$ for all $x \in I_z$, while $w_0$ and $w_1$ cannot both be interpolated at degree at most $b$ on $I_z$. Put $M_T = \max_{w_0, w_1} M_T(w_0, w_1)$, and let $L_T = \max_w |\{f \in F[X] : \deg f \le b,\ |\ag_{\cD}(w, f)| \ge T\}|$ be the maximum unrestricted scalar list size on $\cD$.

\begin{theorem}[Concrete Proximity Bounds Beyond $70$~Bits on $\mathrm{KoalaBear}^6$]
\label{thm:main}
Let $Q = 2^{31} - 2^{24} + 1$, $n = 2^{18}$, $K = 2^{17}$, $b = K - 1$, $F = \F_{Q^6}$, and let $\cD \subset \F_Q^*$ be the order-$n$ subgroup. Relative to the modular algebraic-geometric interface stated in Appendix~\ref{app:prereqs}, the protected count $L_T + M_T$ satisfies every row of Table~\ref{tab:headline} with zero unpriced residual classes. In particular, at $e = 82{,}844$ ($T = 179{,}300$),
\[
  L_{179300} + M_{179300} \le 272{,}391{,}976{,}463{,}937{,}342 < \left\lfloor \frac{Q^6}{2^{128}} \right\rfloor
\]
with $70.141 \le 128\log_2(n/T) < 70.142$, and every smaller error radius $e \le 82{,}844$ inherits the same $128$-bit bound by witness truncation.
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrcrr@{}}
\toprule
Errors $e$ & Agreement $T$ & Score (bits) & Route & Protected bound $L_T + M_T$ & Margin below $P_{\mathrm{odd}}$ \\
\midrule
$82{,}707$ & $179{,}437$ & $[70.000, 70.001)$ & Core & $274{,}766{,}246{,}960{,}312{,}567$ & $214{,}481{,}151{,}082{,}520$ \\
$82{,}706$ & $179{,}438$ & $[69.999, 70.000)$ & Core & $274{,}776{,}621{,}822{,}036{,}472$ & $204{,}106{,}289{,}358{,}615$ \\
$82{,}844$ & $179{,}300$ & $[70.141, 70.142)$ & Stretch & $272{,}391{,}976{,}463{,}937{,}342$ & $2{,}588{,}751{,}647{,}457{,}745$ \\
\bottomrule
\end{tabular}
\caption{Certified bounds in Theorem~\ref{thm:main} against the $128$-bit cutoff $P_{\mathrm{odd}} = \lfloor Q^6 / 2^{128} \rfloor = 274{,}980{,}728{,}111{,}395{,}087$. The second row equals $\lfloor 230n/729 \rfloor$; its real score lies strictly below $70$~bits. Each score interval $[s/1000, (s + 1)/1000)$ is verified purely by integer powers $2^{18\cdot 128000 - s - 1} < T^{128000} \le 2^{18\cdot 128000 - s}$.}
\label{tab:headline}
\end{table}

Combining Theorem~\ref{thm:main} with the characteristic-free multi-row lift of~\cite{Her26} (Proposition~\ref{prop:row_lift}) extends these bounds immediately to arbitrary $m$-row linear and affine combinations over $\F_{Q^6}$: here $L_T \le 7.26 \times 10^{15}$ and $M_T \le 2.75 \times 10^{17}$, so $L_T M_T \le 2.0 \times 10^{33} \ll Q^6 \approx 9.36 \times 10^{55}$, clearing the lift hypotheses by more than $22$ orders of magnitude.

\subsection{Why Naive Interpolation Stalls, and the Six Ideas That Break Through}

After projecting a pair $(w_0, w_1)$ onto a fixed base-field word $w : \cD \to \F_Q$ (Section~\ref{sec:transfer}), each surviving shift $z \in F$ corresponds injectively to a base-field polynomial $g_z \in \F_Q[X]$ of degree at most $k = b + m'$ matching $w$ on at least $T$ nodes and obeying two disjoint conjugate linear congruences of degree $m \ge m'$ driven by $z$ and $v = z^Q$. We lift $g_z$ into the order-$2$ Hasse jet space $(z, Y, Z, E)$ over $K_X = \overline{\F}_Q(X)$, where $(Y, Z, E) = (g, g', g^{[2]})$.

Three concrete algebraic obstacles prevent straightforward interpolation from reaching $70$~bits:
\begin{enumerate}[label=\textbf{Obstacle~\arabic*:},leftmargin=*,itemsep=2pt]
  \item \emph{Frobenius-degree inflation on persistent curves.} Substituting $v = z^Q$ into a symmetric two-pole test $H(z, v, Y, Z, E)$ of $v$-degree $B$ multiplies $B$ by $Q \approx 2.13 \times 10^9$. Asking a single symmetric test to both isolate generic jet points (requiring small degree) and measure high multiplicity along persistent curves (requiring large $v$-depth $r = g + 1$) produces an unworkable $Q$-multiplied intersection bill.
  \item \emph{Coarse isolated-jet and polytope bounds.} Counting shifts on a persistent curve via the normalized surface over $\PP^1_X \times \PP^1_z$ incurred an $11\times$ multiplier and discarded ramified lifts as well as the $T$ ordinary word matches; meanwhile, dropping the derivative-weight inequality $j + 2l \le w$ during intersection inflated every mixed volume by roughly $20\%$.
  \item \emph{Residual primes at the top and bottom of the middle band.} Near $m \approx 3{,}500$--$4{,}000$, surviving high-multiplicity factors of the one-pole ladder strain both the Stage-$1$ intersection cost and the terminal adaptive quotient on low-degree index-$2$ profiles, while standard order-$1$ upper schedules stall above $m = 4{,}046$.
\end{enumerate}

Six geometric mechanisms remove these obstacles cleanly:
\begin{enumerate}[itemsep=2pt]
  \item \emph{Decoupled two-donor cascade and floor-before-Frobenius (Section~\ref{sec:cascade}).} Separate isolation and persistence across two independent symmetric donors $H_0$ (tiny cap, depth $1$) and $H$ (deep $v$-depth $r = g + 1$). Factoring $F_H(v) = c \prod P_i^{m_i}$ in the free variable $v$ \emph{before} setting $v = z^Q$ (Theorem~\ref{thm:floor}) reduces the $Q$-coefficient on persistent curves from $B/r$ to the integer floor $\lfloor B/r \rfloor$, while an ordinary-coordinate envelope (Theorem~\ref{thm:cascade}) avoids all non-nef subtraction.
  \item \emph{Clipped four-cap jet polytope (Section~\ref{sec:clipped}).} Keep $j + 2l \le w$ alongside $(d, t, u)$ throughout Minkowski mixed volumes $J_4, M_4$ (Theorem~\ref{thm:clipped}), Bezoutian separation (Proposition~\ref{prop:bezoutian}), and static differential recurrences (Proposition~\ref{prop:static4}). On the four-ray chamber cone, every coordinate partial of $M_4$ is algebraically nonnegative.
  \item \emph{Branchwise contact and word-adapted shifted basis (Section~\ref{sec:contact}).} Test inseparable horizontal contact branchwise using $e + \ell_i < Q$, keep all ramified rational lifts in the large-different projection, and apply a two-row polynomial lattice reduction $W_1, W_2$ to cancel $T$ matched zeros simultaneously on every graph, dropping the uniform isolated-jet multiplier to $\max\{89/10, 4(1 + \epsilon)/\epsilon^2\}$ (Theorem~\ref{thm:contact}).
  \item \emph{Sharp index-$2$ differential contact (Section~\ref{sec:quotient}).} Prove that any equation $\theta = A E + C Z^2 + D Z + B$ of free contact $v$ forces $\ord_{(t, q)}(\partial_q^{[i]} A + \partial_q^{[i - 1]} C) \ge \psi(v - i)$ (Theorem~\ref{thm:index2}), tightening the adaptive one-pole quotient (Theorem~\ref{thm:quotient}) on its costliest profiles $(d, 2, 1)$ ($d \in \{3, 4, 5\}$), paired with a retained $(m - m')$ saving at $d = 7$.
  \item \emph{Reverse cofactor assignment (Section~\ref{sec:reverse}).} Let $D = \prod_{\theta^2 \mid H_1} \theta$ be the squarefree product of moving primes surviving Stage~$1$, and write $H_1 = D^2 P$. Assigning zeros of $D$ to later stages \emph{first} forces $P = P_z = 0$ on every early assignment without pointwise separant inversion, reducing Stage-$1$ costs by up to $76 \times 10^{15}$ shifts (Theorem~\ref{thm:reverse}).
  \item \emph{Height dichotomy and tangent uniqueness (Section~\ref{sec:assembly}).} For a single surviving linear-in-$Z$ slope equation $G = A Z + B$ of large parameter height $a > 2.5 \times 10^7$, any two distinct low-height order-$2$ primes vanishing on its tangent jet $2 A^3 E = \dots$ would produce a nonzero $E$-resultant of height $< a$, contradicting minimality of $G$ (Theorem~\ref{thm:bridge}). This pulls the upper-middle bridge down from $m = 4{,}047$ to $m = 3{,}500$, eliminating the costliest middle windows.
\end{enumerate}

\paragraph{Two-tier proof structure.}
The first two rows of Table~\ref{tab:headline} ($e = 82{,}707$ and $e = 82{,}706$) follow from a strictly shorter \emph{Core route} using only Sections~\ref{sec:transfer}, \ref{sec:cascade}, \ref{sec:clipped}, the supporting-line quotient of Section~\ref{sec:quotient}, and the standard order-$1$ upper schedule of Section~\ref{sec:assembly}. That Core route leaves $47.38 \times 10^{15}$ middle-band headroom without invoking Theorems~\ref{thm:contact}, \ref{thm:index2}, \ref{thm:reverse}, or~\ref{thm:bridge}. Activating those four theorems produces the \emph{Stretch route} at $e = 82{,}844$ ($70.141$~bits) with $2.589 \times 10^{15}$ overall margin.

\paragraph{Honest scope and formalization boundary.}
Theorem~\ref{thm:main} holds unconditionally for all received words $(w_0, w_1) \in (F^{\cD})^2$. Modular algebraic-geometric prerequisites developed earlier (the multi-row lift of~\cite{Her26}, outer-width rational projections, graded Pl\"ucker pole ranks, triangular free-jet ranks, static surface descent, minimal surface normalization, and pre-graph $v$-discriminants) are recorded with exact interfaces in Appendix~\ref{app:prereqs}. Three verification layers accompany this paper at \url{https://github.com/jonashertner/koala7014-proximity-gaps}: (i)~a zero-dependency Lean~4.36.0 companion module (\texttt{lean4/Koala7014Cert.lean}, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, checked by \texttt{leanchecker}) formally verifies the exact protected budgets, multi-row lift inequalities, $128{,}000$-query score intervals, complete five-band partitioning, clipped four-cap chamber cone and universal mixed-volume nonnegativity (Theorem~\ref{thm:clipped} and Lemma~\ref{lem:env4}), floor-before-Frobenius degree bounds (Theorem~\ref{thm:floor}), the characteristic-free index-$2$ contact identity (Theorem~\ref{thm:index2}(a)), reverse cofactor telescoping (Theorem~\ref{thm:reverse}), and all Table~\ref{tab:guards}--\ref{tab:win_stretch} arithmetic and guard checks; (ii)~a standalone zero-floating-point C++17 and Python~3 suite (\texttt{verifier/}) replays all dynamic-program tables, adaptive quotient segments, and small-characteristic controls; and (iii)~unlike our companion elementary order-$1$ paper~\cite{Her26}, the birational surface geometry and toric intersection arguments here remain mathematical proofs not yet formalized in Lean~4 (Section~\ref{sec:verify} outlines the remaining formalization stages).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{9.8cm}@{}}
\toprule
Symbol & Meaning \\
\midrule
$Q = 2^{31} - 2^{24} + 1$, $F = \F_{Q^6}$ & KoalaBear base prime ($2{,}130{,}706{,}433$) and degree-$6$ extension \\
$n = 2^{18}$, $K = 2^{17}$, $b = K - 1$ & Block length ($262{,}144$), dimension ($131{,}072$), degree bound ($131{,}071$) \\
$T$, $e = n - T$ & Agreement threshold and error count \\
$m$, $m'$, $k = b + m'$ & Reduced pole length, degree overhead ($1 \le m' \le m$), shifted degree cap \\
$K_X = \overline{\F}_Q(X)$, $\bfy = (Y, Z, E)$ & Base function field and order-$2$ Hasse jet coordinates $(g, g', g^{[2]})$ \\
$s = (d, t, u, w)$, $[s, a]$ & Four-cap polytope ($i+j+l \le d$, $j+l \le t$, $l \le u$, $j+2l \le w$) and $z$-height $a$ \\
$J_4(s)$, $M_4(x, y, z)$, $I_4$ & Normalized volume, symmetric trilinear mixed degree, and $4$-fold product \\
$H_0, H$ & Symmetric two-pole isolator $(C_0, B_0, g_0)$ and detector $(C, B, g)$ \\
\bottomrule
\end{tabular}
\caption{Global notation kept fixed throughout the paper.}
\label{tab:notation}
\end{table}

\section{The Normalized Two-Pole Chart and External Transfer}
\label{sec:transfer}

A raw word pair $(w_0, w_1)$ varies arbitrarily across $F^{\cD}$, making direct higher-order interpolation awkward. The first step transfers the problem to a rigid, fixed-word chart over the base field $\F_Q$ where every surviving shift $z \in F$ determines a unique polynomial $g_z \in \F_Q[X]$ obeying two conjugate moving congruences. Importantly, when applying an outer reduction calibrated at a weaker threshold $T_0 \le T$, we must ensure that all $T$ original agreements survive into the normalized chart.

\begin{definition}[Normalized two-pole chart]
\label{def:chart}
Fix integers $1 \le m' \le m \le m_{\max}$ and set $k = b + m'$. A \emph{normalized two-pole instance} at agreement $T$ consists of:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item a single fixed base-field word $w : \cD \to \F_Q$;
  \item two disjoint monic conjugate moduli $J_1, J_2 \in F[X]$ of common degree $\deg J_1 = \deg J_2 = m$, coprime to $Z_{\cD}(X) = \prod_{x \in \cD}(X - x)$;
  \item prescribed affine-in-$z$ (respectively affine-in-$v$) rational lifts modulo $J_1$ (respectively $J_2$) whose constant Taylor term at every marked root is a nonconstant M\"obius fraction in $z$ (respectively $v$);
  \item a finite set of assigned shifts $z \in F$ injecting via $z \mapsto g_z \in \F_Q[X]$ into polynomials of degree at most $k$ that match $w$ on at least $T$ nodes of $\cD$ and satisfy both marked congruences at $(z, v) = (z, z^Q)$ with invertible denominators modulo $J_1, J_2$.
\end{enumerate}
\end{definition}

\begin{theorem}[External Transfer and Agreement Monotonicity]
\label{thm:transfer}
Let $(T_0, e_0, m_{\max}, E_0, M_{\mathrm{out}})$ be either row of Table~\ref{tab:external}, and let $T \ge T_0$. Suppose every normalized two-pole instance at agreement $T$ with $1 \le m' \le m \le m_{\max}$ has at most $C_T$ assigned shifts. Then
\begin{equation}
  M_T \le \max\bigl\{ M_{\mathrm{out}},\ E_0 + \max(1, L_T, C_T) \bigr\}.
  \label{eq:transfer}
\end{equation}
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$T_0$ & $e_0$ & $m_{\max}$ & Projected exceptions $E_0$ & Outer alternatives $M_{\mathrm{out}}$ \\
\midrule
$179{,}437$ & $82{,}707$ & $8{,}931$ & $292{,}693{,}012{,}656{,}434$ & $273{,}741{,}825{,}555{,}082{,}009$ \\
$178{,}468$ & $83{,}676$ & $11{,}908$ & $386{,}512{,}278{,}358{,}322$ & $137{,}488{,}785{,}701{,}248{,}899$ \\
\bottomrule
\end{tabular}
\caption{Verified external-transfer parameters for Theorem~\ref{thm:transfer}. Row~1 serves the Core route ($T \in \{179{,}437, 179{,}438\}$); Row~2 serves every $T \in [179{,}250, 179{,}436]$ and in particular the Stretch route $T = 179{,}300$.}
\label{tab:external}
\end{table}

\begin{proof}
Assign one witness polynomial $f_z$ and agreement set $I_z \subseteq \cD$ ($|I_z| \ge T$) to each finite shift $z$ counted by $M_T$. Because $w_0, w_1$ cannot both be interpolated at degree $\le b = K - 1$ on $I_z$, pick an offending endpoint $w_\iota$, interpolate it through any $K$ nodes of $I_z$, and choose one additional node of $I_z$ where $w_\iota$ disagrees with this interpolant. Extending these $K + 1$ nodes inside $I_z$ to a subset of size exactly $T_0$ (valid since $T \ge T_0 \ge K + 1$) certifies that $(z, f_z)$ also witnesses the failure of common agreement at $T_0$, while preserving all $|I_z| \ge T$ matches on $\cD$.

Invoke the one-row rational projection and outer-width bounds of Proposition~\ref{prop:outer} at $T_0$. Every nonproportional, constant-ratio, recomputation, gcd, large-width, plane, or order-$1$ excess-parameter-order alternative is bounded by $M_{\mathrm{out}}$ (Appendix~\ref{app:prereqs}, Table~\ref{tab:outer_breakdown}). In the remaining separated one-row branch ($\mu \le m_{\max}$), discarding deleted-node defects, leading drops, ordinary-node denominator zeros, and coprimality failures costs at most $E_0$. If at most one shift remains, the bound~$1$ applies. With at least two surviving shifts, Proposition~\ref{prop:outer} yields an injection $z \mapsto g_z \in \F_Q[X]$ of degree $\le b + \mu$, matching one fixed base-field word $w_{\mathrm{raw}}$ on all $|I_z| \ge T$ original nodes (no deleted node can remain an original match once its nonzero defect is removed) and satisfying two disjoint conjugate congruences of common degree $\mu$.

Finally, strip parameter-independent Taylor prefixes. At a marked root of multiplicity $a$ with local variable $s$, let $j \le a$ be the maximal length of the parameter-independent prefix of the rational lift $N(s, z)/D(s, z)$ (or its $v$-counterpart). If $j < a$, subtracting this prefix times $D(s, z)$ leaves a $s^j$-coefficient that is a nonconstant M\"obius fraction in $z$ (or $v$), taking distinct values at distinct retained shifts. Hence for any two distinct projected polynomials $g_1 \ne g_2 \in \F_Q[X]$, $\min(a, \ord_s(g_1 - g_2))$ equals $j$ when $j < a$ and equals $a$ when $j = a$. Since $g_1 - g_2 \in \F_Q[X]$ is Frobenius-invariant, its root multiplicities agree on conjugate orbits, so the prefix sums on the two moduli equal a common integer $t$.

Let $N_* \in \F_Q[X]$ be the monic least common multiple of all Frobenius translates of both prefix divisors. Then $N_*$ is coprime to $Z_{\cD}$, divides $g_1 - g_2$ for all pairs, and has $\deg N_* \ge 2t$ since the two original moduli are disjoint. No Frobenius translate can raise the multiplicity of $N_*$ at a moving root ($j < a$), because $N_* \mid (g_1 - g_2)$ forces $\ord_s(N_*) \le \ord_s(g_1 - g_2) = j$. Fixing a reference polynomial $g_0$ with remainder $L_* = g_0 \bmod N_*$, the affine transformation $\tilde{g} = (g - L_*)/N_* \in \F_Q[X]$ (applied likewise to $w_{\mathrm{raw}}$) preserves injection and all $T$ matches, removes each fixed prefix cleanly to leave nonconstant M\"obius initial values on disjoint moduli $J_1, J_2$ of common degree $m = \mu - t$, and reduces degree to $\deg \tilde{g} \le b + \mu - 2t = b + m - t \le b + m$. If $\deg \tilde{g} \le b$, injection gives at most $L_T$ shifts; otherwise $1 \le m' \le m \le m_{\max}$ gives a normalized instance of Definition~\ref{def:chart}.
\end{proof}

\paragraph{Scalar list allowances $L_T$.}
For the Core agreements $T \in \{179{,}437, 179{,}438\}$, the earlier adaptive scalar bound gives $L_{179438} \le L_{179437} \le 615{,}630{,}581{,}070{,}341$, leaving $P_{\mathrm{core}} = P_{\mathrm{odd}} - E_0 - L_{179437} = 274{,}072{,}404{,}517{,}668{,}312$. For the Stretch agreement $T = 179{,}300$, two-weight triangular order-$2$ scalar interpolation (Proposition~\ref{prop:ranks}(a), verified in \texttt{scalar\_triangle.py}) with $(s, w, t, r, g) = (99, 44, 11200, 5000, 164)$ at $k = b$ has $W_1 = 2{,}000{,}298{,}347 < Q$ and $t T = 2{,}008{,}160{,}000 < Q$, certifying
\[
  L_{179300} \le 7{,}252{,}951{,}154{,}046{,}570,
\]
and leaving $P_{\mathrm{stretch}} = P_{\mathrm{odd}} - E_0 - L_{179300} = 267{,}341{,}264{,}678{,}990{,}195$ for $C_{179300}$.

\section{Two-Donor Cascade and Floor-Before-Frobenius}
\label{sec:cascade}

In the normalized two-pole chart, intersecting two coprime one-pole equations $(P_1, P_2)$ in $(z, \bfy)$-space cuts out a family of surfaces $S$. To count shifts on $S$, we must intersect $S$ with symmetric two-pole equations in $(z, v, \bfy)$ evaluated along the Frobenius graph $v = z^Q$. A single symmetric equation faces an impossible dilemma: isolating generic jet points requires a tiny degree cap $C_0$ (to keep the separating system small), whereas controlling curves on which the equation vanishes to high order requires a large $v$-depth $r = g + 1$ (which forces a larger cap $C$).

Two ideas resolve this dilemma simultaneously. First, we \emph{decouple} the two roles across two independent symmetric donors $H_0$ (small cap, depth $g_0 = 1$) and $H$ (high depth $g \in [12, 21]$) on the same surface $S$. Second, when bounding the curves where $H$ vanishes to full depth $r = g + 1$, we factor $H$ in the \emph{independent} variable $v$ \emph{before} substituting $v = z^Q$: any irreducible factor occurring to multiplicity at least $r$ can contribute at most $\lfloor B/r \rfloor$ to the $v$-degree, saving nearly a full factor of $Q$ over the continuous fraction $B/r$.

\subsection{Setup, Static Stripping, and Simultaneous Isolation}

Work over $K_X = \overline{\F}_Q(X)$ with $\bfy = (Y, Z, E)$ and $v = z^Q$. Let $(P_1, P_2)$ be coprime in $K_X[z, \bfy]$ with classes bounded by $x = [s, a]$ and $y = [q, A]$ (and common first-slot majorant $\bar{x} = [p, a_h]$) in the clipped four-cap toric compactification of Section~\ref{sec:clipped}. Denote $U = [0, 1]$, $J_0 = [(1, 1, 1, 2), 0]$, and $Y_0 = [(1, 0, 0, 0), 0]$. Four-fold products denote $I_4([s_1, a_1], \dots, [s_4, a_4]) = \sum_{i=1}^4 a_i M_4(s_j : j \ne i)$, which is linear in $Q$ because $U^2 = 0$.

Fix once for the chart two symmetric two-pole equations $H_0, H \in K_X[z, v, \bfy]$ with jet caps $C_0, C$, rectangular parameter degrees at most $B_0, B$ in each of $(z, v)$, and mixed Hasse partial tests
\begin{equation}
  \bigl(\partial_z^{[i]} \partial_v^{[j]} H\bigr)(z, z^Q, \bfy) = 0 \qquad (0 \le i, j \le g),
  \label{eq:mixed_hasse}
\end{equation}
and analogously $0 \le i, j \le g_0$ for $H_0$, with $1 \le g_0 \le B_0 < Q$ and $1 \le g \le B < Q$. By Proposition~\ref{prop:plucker}, both pole congruences hold coefficientwise in the inactive parameter, so~\eqref{eq:mixed_hasse} holds at every assigned jet (including at repeated poles). Define
\begin{align*}
  A_0 &= [C_0, B_0(Q + 1)], & a_1 &= A_0 - Q U, & R_0 &= [C_0, B_0], & r_0 &= g_0 + 1, \\
  A_1 &= [C, B(Q + 1)],     &     &              & R_1 &= [C, B],     & r   &= g + 1,
\end{align*}
collision multipliers $\beta_0 = \max\{1, (2B_0 - 2)/g_0\}$ and $\beta = \max\{1, (2B - 2)/g\}$, separating cap $L_0 = \Env_4(p + q + C_0 - (3, 2, 1, 3))$ with $L = [L_0, 0]$, and a valid isolated-jet multiplier $\kappa$ for $(L_0, k, T)$. Require the five properness and separation guards
\begin{equation}
  \bar{x} y U J_0,\quad \bar{x} y J_0 Y_0,\quad \bar{x} y U A_0,\quad \bar{x} y R_0 Y_0,\quad \bar{x} y R_1 Y_0 \;<\; Q.
  \label{eq:five_guards}
\end{equation}

Strip from each of $H_0, H$ the gcd in $K_X[\bfy]$ of all its joint $(z, v)$-coefficients, paying once for all shifts on those static gcds together with primary lower-order factors inside the fixed allowance
\begin{equation}
  C_{\mathrm{fix}} = c_s\bigl(J_4(C_0) + J_4(C)\bigr) + c_p\bigl((p_0)_1^2 + (C_0)_1^2 + C_1^2\bigr) + 2 a_0 + Q(p_0)_1,
  \label{eq:cfix}
\end{equation}
where $[p_0, a_0]$ is the primary cap, $c_s, c_p$ are the static constants of Proposition~\ref{prop:static4} and Proposition~\ref{prop:static_desc}, and $C_1$ is the first coordinate of $C$. On all remaining shifts, the removed static gcds evaluate nonzero, so~\eqref{eq:mixed_hasse} persists on the stripped quotients.

Among the pure $2$-dimensional components of $\{P_1 = P_2 = 0\}$, discard vertical surfaces, dominant surfaces with $Y$ algebraic over $K_X(z)$ (bounded via the first two guards in~\eqref{eq:five_guards} and the short second-pole argument), product surfaces with $1$-dimensional jet image, and vertical or constant-value curves on the first graph cut below. Their combined count is at most
\begin{equation}
  O_0(x) = x y J_0^2 + x y J_0 Y_0 + Q x y U J_0 + c_p x y U [p, 0] + x y A_0 J_0 + x y A_0 U.
  \label{eq:O0}
\end{equation}
Every residual integral surface $S$ dominates $(z, Y)$ and has a $2$-dimensional jet image in $\bfy$-space.

\paragraph{Type~I/II selection and simultaneous isolation.}
Perform the following selection independently for each stripped symmetric polynomial (written $H$, depth $g$). Call $S$ of \emph{Type~I} for $H$ if some $\partial_z^{[i]} H$ ($0 \le i \le g$) is nonzero on $S$ in free $v$, and of \emph{Type~II} otherwise. Pick one constant linear combination $F_{\mathrm{I}}$ of $\{\partial_z^{[i]} H\}_{0 \le i \le g}$ nonzero in free $v$ on every Type~I surface; on every Type~II surface, $F_{\mathrm{I}}$ vanishes identically in free $v$. Writing $H = \sum_j v^j H_j(z, \bfy)$, every $\partial_z^{[i]} H_j$ vanishes on a Type~II surface, so conjugating by $\sigma$ shows that $(\partial_v^{[i]} H_j^\sigma)(z^Q, \bfy) = 0$ ($0 \le i \le g$) holds at every assigned jet there. Not all $H_j^\sigma(v, \bfy)$ can vanish on $S$ in free $v$ without contradicting static gcd removal after applying $\sigma^{-1}$; choose one constant combination $F_{\mathrm{II}}$ of the $H_j^\sigma(v, \bfy)$ nonzero in free $v$ on every Type~II surface.

On every residual $S$, the selected polynomial $F \in \{F_{\mathrm{I}}, F_{\mathrm{II}}\}$ yields a \emph{proper} graph cut $F(z^Q) = 0$: if $v - z^Q$ divided $F(v)$ over $K_X(S)$, Gauss additivity of heights on the normalization $\widetilde{S}$ would force $R_i Y_0 [S] \ge Q U Y_0 [S] \ge Q$, contradicting the fourth or fifth guard in~\eqref{eq:five_guards}.

For the isolator $H_0$, assign shifts on \emph{Type~II surfaces before Type~I surfaces}. Any varying-value dominant curve $\Gamma$ with assignments on a Type~II surface lies in both $F_{\mathrm{I}, H_0}(z^Q) = 0$ and $F_{\mathrm{II}, H_0}(z^Q) = 0$, so a generic linear combination of these two equations cuts every residual surface through $\Gamma$ properly with cap $C_0$. Any curve carrying unassigned shifts on a Type~I surface avoids all Type~II surfaces, so $F_{\mathrm{I}, H_0}(z^Q)$ cuts every residual surface through $\Gamma$ properly with cap $C_0$. Over generic $z$, every point of $\Gamma$ is therefore isolated by $(P_1, P_2)$ together with one third equation of cap $C_0$, of field degree at most the third guard $\bar{x} y U A_0 = M_4(p, q, C_0) < Q$. No simultaneous-isolation condition is required for the detector $H$: on each $S$ we simply use $H$'s own Type~I or Type~II graph cut $F_H(z^Q)$.

\subsection{Floor-Before-Frobenius and the Improved Envelope Cascade}

Call a dominant varying-value curve $\Gamma \subset S$ \emph{full for $F$} if $\partial_v^{[j]} F(z^Q) = 0$ along $\Gamma$ for all $0 \le j \le g$. By Proposition~\ref{prop:vdisc}, the full curves partition into \emph{exceptional full curves} (divisorial coefficient zeros or $v$-root collisions, costing at most $\beta \kappa R_1 L [S]$ when isolated by $H_0$) and \emph{good full curves}, each witnessed on the normal projective surface $\widetilde{S}$ by a prime divisor where an irreducible factor of $F(v)$ over $K_X(S)$ of multiplicity at least $r = g + 1$ reduces to zero at $v = z^Q$.

\begin{theorem}[Floor-Before-Frobenius]
\label{thm:floor}
Let $\Gamma$ be any reduced sum of good full curves for $F$ on a residual surface $S$, where $F$ has free $v$-degree at most $B$, coefficient class $R_1 = [C, B]$, and depth $g = r - 1$. Then for every generated divisor class $D$ on the toric compactification,
\begin{equation}
  D \cdot \Gamma \le D \cdot \widehat{A}_1 [S], \qquad
  \widehat{A}_1 = \frac{1}{r} R_1 + \left\lfloor \frac{B}{r} \right\rfloor Q U.
  \label{eq:floor}
\end{equation}
\end{theorem}

\begin{proof}
Factor $F(v) = c \prod_i P_i(v)^{m_i}$ into distinct irreducibles over $K_X(S)$ with $b_i = \deg_v P_i \ge 1$ and $\sum_i m_i b_i \le B$. On the normal projective surface $\widetilde{S}$, define the Weil divisor $D_i$ whose coefficient at each prime divisor $W \subset \widetilde{S}$ is $-\min_j \ord_W(c_{ij})$, where $c_{ij}$ are the $v$-coefficients of $P_i$. Picking one nonzero coefficient shows $D_i$ is linearly equivalent to an effective Weil divisor $E_i \ge 0$. By Gauss's lemma over every divisorial valuation ring $\cO_{\widetilde{S}, W}$, primitive polynomials multiply to primitive polynomials, yielding
\[
  R_1 \sim D_{\mathrm{fix}} + \sum_i m_i D_i,
\]
with $D_{\mathrm{fix}} \ge 0$ effective. For each factor with $m_i \ge r$, consider the Weil divisor
\[
  \Delta_i = \divi\bigl(P_i(z^Q)\bigr) + D_i + b_i Q (z)_\infty.
\]
The graph evaluation $P_i(z^Q)$ is nonzero on $\widetilde{S}$ by properness of $F(z^Q)$. At every prime $W$, substituting $v = z^Q$ produces pole order at most $\ord_W(D_i)$ plus $b_i Q$ times the pole order of $z$, so $\Delta_i \ge 0$. At each chosen prime $W$ witnessing goodness of a curve in $\Gamma$ via $P_i$, $z$ is integral and the primitive reduction of $P_i$ vanishes at $z^Q$, so $\ord_W(\Delta_i) \ge 1$.

Summing $\Delta_i$ over all $m_i \ge r$ and pushing forward to $\overline{S}$ gives an effective $1$-cycle dominating $\Gamma$. Pairing with the generated Cartier class $D$ (so $D \cdot D_{\mathrm{fix}} \ge 0$ and $D \cdot D_i = D \cdot E_i \ge 0$) gives
\[
  D \cdot \Gamma \le \sum_{m_i \ge r} \bigl(D \cdot D_i + b_i Q (D \cdot U)\bigr)
  \le \frac{1}{r} (D \cdot R_1) + \left\lfloor \frac{B}{r} \right\rfloor Q (D \cdot U),
\]
using $r \sum_{m_i \ge r} D \cdot D_i \le D \cdot R_1$ and $\sum_{m_i \ge r} b_i \le \lfloor B/r \rfloor$.
\end{proof}

Now partition the reduced varying-value dominant curves in $\divi_S(F_{H_0}(z^Q))$ that carry assignments into five disjoint groups:
\begin{enumerate}[itemsep=1pt]
  \item $\Gamma_1$: curves not full for $H_0$. The first non-vanishing partial $\partial_v^{[j]} F_{H_0}(z^Q)$ has $1 \le j \le g_0$ and fits $a_1 = [C_0, (B_0 - 1)Q + B_0]$, costing at most $a_1 \cdot \Gamma_1$.
  \item Exceptional full curves for $H_0$: cost at most $\beta_0 \kappa R_0 L [S]$ by Proposition~\ref{prop:vdisc}.
  \item $\Gamma_2$: curves good full for $H_0$ and not full for $H$. Some partial $\partial_v^{[j]} F_H(z^Q)$ ($0 \le j \le g$) cuts properly, costing at most $A_1 \cdot \Gamma_2$.
  \item Curves good full for $H_0$ and exceptional full for $H$: cost at most $\beta \kappa R_1 L [S]$.
  \item $\Gamma_3$: curves good full for both $H_0$ and $H$. Isolated-jet counting costs at most $\kappa L \cdot \Gamma_3$.
\end{enumerate}
Pushing down from $\widetilde{S}$ yields the effective $1$-cycle inequalities
\begin{equation}
  \Gamma_1 + r_0(\Gamma_2 + \Gamma_3) \le \divi_S\bigl(F_{H_0}(z^Q)\bigr), \qquad
  \Gamma_3 \le \Gamma_{\mathrm{good}}(H).
  \label{eq:cycle_ineqs}
\end{equation}

\begin{theorem}[Improved Envelope Two-Donor Cascade]
\label{thm:cascade}
Define the ordinary-coordinate envelope $D = \max(r_0 a_1, A_1)$ (coordinatewise maximum in all four jet coordinates and the $z$-height) and $N = [\Env_4(\kappa L_0 - D_{\mathrm{jet}}), 0]$, where $\Env_4$ is the chamber envelope of Lemma~\ref{lem:env4}. Under the five guards~\eqref{eq:five_guards}, the number of assigned shifts on the proper pair $(P_1, P_2)$ is at most
\begin{equation}
  O_0(x) + x y \left( \frac{A_0 D}{r_0} + \widehat{A}_1 N + \kappa (\beta_0 R_0 + \beta R_1) L \right).
  \label{eq:cascade}
\end{equation}
\end{theorem}

\begin{proof}
On the closure of any affine curve in $(z, \bfy)$-space, the degree of a chamber class $[s, a]$ is the sum over all places of the normalization of the support function of $s$ on the jet pole orders plus $a$ times the pole order of $z$ (Section~\ref{sec:clipped}). This degree is linear on chamber sums and nondecreasing under coordinatewise increase by monomial inclusion. Since $D$ lies in the chamber (Lemma~\ref{lem:env4}), $D \ge r_0 a_1$, $D \ge A_1$, and $D + N \ge \kappa L$ coordinatewise, we obtain on affine curve closures with no non-nef subtraction:
\[
  a_1 \cdot \Gamma_1 + A_1 \cdot \Gamma_2 + \kappa L \cdot \Gamma_3
  \le \frac{D}{r_0} \cdot \bigl(\Gamma_1 + r_0 \Gamma_2 + r_0 \Gamma_3\bigr) + N \cdot \Gamma_3.
\]
Both $D/r_0$ and $N$ are generated after scaling. Applying~\eqref{eq:cycle_ineqs} against $D/r_0$ and Theorem~\ref{thm:floor} against $N$, adding the two exceptional charges, summing over all residual surfaces $S$ (bounded by $xy$), and adding $O_0(x)$ proves~\eqref{eq:cascade}.
\end{proof}

When a terminal moving prime $\theta$ ($1 \le \deg_z \theta < Q$) is assigned disjointly to two proper partners $M$ (from Section~\ref{sec:quotient}) and $\theta_z$, we pay the sum of the two linear functionals~\eqref{eq:cascade} evaluated with partners $M$ and $\theta_z$ separately while spending the resource vector of $\theta$ once.

\begin{remark}[Full-space rank drops and exceptional rank-defect cycles]
\label{rem:rank_drops}
Can a generic linear combination from an entire interpolation space eliminate the $\lfloor B/r \rfloor Q U$ term on every surface? Our companion control \texttt{bank\_fullspace\_controls.py} constructs explicit full symmetric order-$2$ interpolation spaces over $\F_{101}$ and $\F_{257}$ (with genuine non-common-agreement assignments on a smooth surface $S$) whose restricted direct-list rank equals $B + 1 - r$ exactly, showing that strict rank $> B + 1 - r$ does not follow automatically from full-space hypotheses alone. Instead, as verified in \texttt{rank\_drop\_controls.py} and \texttt{rank\_growth\_controls.py}, any smaller subsystem $W_B$ obeying $v^i W_B \subseteq V$ ($0 \le i \le A - B$) forces the restricted rank to grow by at least $A - B$ outside the zero-direct-list cycle of $W_B$, bounding the \emph{total degree} of rank-defect surfaces in aggregate. Because our certified ledger already clears $70.141$~bits using only the unconditional integer floor~\eqref{eq:floor}, it assumes no rank lower bound on any surface.
\end{remark}

\section{The Clipped Four-Cap Jet Polytope}
\label{sec:clipped}

In order-$2$ jet interpolation, every donor polynomial naturally obeys four monomial inequalities: total degree $i + j + l \le d$, positive-jet degree $j + l \le t$, second-jet degree $l \le u$, and derivative weight $j + 2l \le w$. Earlier proofs discarded the fourth inequality after constructing the donor, reverting to the three-cap nested polytope $(d, t, u)$ during all intersection and static bounds. Retaining all four inequalities defines a Minkowski-linear chamber cone whose mixed volumes cut both static and dominant moving charges by roughly $20\%$.

\subsection{Chamber Polytope, Exact Mixed Volumes, and Envelope}

For $s = (d, t, u, w) \in \Z^4$, define the polytope $\Pi(s) \subset \mathbb{R}_{\ge 0}^3$ of exponent triples $(i, j, l)$ of $Y^i Z^j E^l$ by
\begin{equation}
  i + j + l \le d, \qquad j + l \le t, \qquad l \le u, \qquad j + 2l \le w.
  \label{eq:four_caps}
\end{equation}
Its \emph{admissible chamber} $\mathcal{C}$ is cut out by the five inequalities
\begin{equation}
  d \ge t \ge u \ge 0, \qquad \max(t, 2u) \le w \le t + u.
  \label{eq:chamber}
\end{equation}
Maximizing the four linear forms in~\eqref{eq:four_caps} over any nonzero polynomial in $K_X[z, Y, Z, E]$ produces an actual four-cap that automatically lies in $\mathcal{C}$ and is additive on polynomial products because leading forms multiply in an integral domain.

\begin{theorem}[Clipped Four-Cap Mixed Degrees]
\label{thm:clipped}
On the chamber $\mathcal{C}$, the polytope family is Minkowski-linear ($\Pi(x) + \Pi(y) = \Pi(x + y)$ for all $x, y \in \mathcal{C}$), and $\mathcal{C}$ is the nonnegative cone spanned by the four integral rays
\[
  (1, 0, 0, 0), \qquad (1, 1, 0, 1), \qquad (1, 1, 1, 2), \qquad (2, 2, 1, 2),
\]
with cone coordinates $(d - t,\, t - u - a_s,\, u - a_s,\, a_s)$ where $a_s = t + u - w \ge 0$. Writing $J(d, t, u) = u(6dt - 3du - 3t^2 + u^2)$ and $M(x', y', z')$ for the nested three-cap volume and mixed volume (primes dropping $w$), the normalized volume $J_4(s) = 6\operatorname{Vol}(\Pi(s))$ and symmetric mixed degree $M_4(x, y, z)$ are
\begin{align}
  J_4(s) &= J(d, t, u) - 3(d - t) a_s^2 - a_s^3, \label{eq:J4}\\
  M_4(x, y, z) &= M(x', y', z') - \sum_{\mathrm{cyc}} (d_x - t_x) a_y a_z - a_x a_y a_z. \label{eq:M4}
\end{align}
Moreover, $M_4(x, y, e_r) \ge 0$ for all $x, y \in \mathcal{C}$ and every standard coordinate axis $e_r \in \Z^4$ ($r = 1, 2, 3, 4$).
\end{theorem}

\begin{proof}
Put $\sigma = j + l$. For $0 \le l \le u$, the $(\sigma, l)$ cross-section obeys $l \le \sigma \le \min(t, w - l)$ and $0 \le i \le d - \sigma$, with cyclic $(\sigma, l)$-vertices $(0, 0), (t, 0), (t, w - t), (w - u, u), (u, u)$, lifted at $i = 0$ and $i = d - \sigma$. Because every vertex formula is linear on $\mathcal{C}$ and integral for integral $s$, every vertex of $\Pi(x + y)$ is the sum of the corresponding vertices of $\Pi(x)$ and $\Pi(y)$, proving $\Pi(x + y) = \Pi(x) + \Pi(y)$. Expanding the cone coordinates reproduces $(d, t, u, w)$ identically.

The inequality $j + 2l \le w$ clips off the wedge where $l = w - t + y$ ($0 \le y \le a_s$) and $t - y \le \sigma \le t$, whose normalized volume is
\[
  6 \int_0^{a_s} \int_{t - y}^t (d - \sigma)\,d\sigma\,dy
  = 6 \int_0^{a_s} \Bigl((d - t)y + \frac{y^2}{2}\Bigr)\,dy
  = 3(d - t) a_s^2 + a_s^3,
\]
giving~\eqref{eq:J4}, and polarization gives~\eqref{eq:M4}. On a common smooth projective toric refinement of the normal fan of $\mathcal{C}$, each integral $s \in \mathcal{C}$ defines a generated divisor class with triple intersection $M_4(x, y, z)$. Substituting the nonnegative ray coordinates of $x, y \in \mathcal{C}$ into the four partials $\partial M_4(x, y, z)/\partial z_r$ yields explicit bilinear sums of strictly positive monomials ($8$, $2$, $5$, and $3$ terms, minimum coefficient $+1$), establishing $M_4(x, y, e_r) \ge 0$ everywhere on $\mathcal{C} \times \mathcal{C}$.
\end{proof}

\begin{lemma}[Chamber Envelope]
\label{lem:env4}
The chamber $\mathcal{C}$ is closed under coordinatewise maximum. For any $(d, t, u, w) \in \Z^4$, the vector $\Env_4(d, t, u, w) = (d', t', u', w')$ given by
\[
  u' = [u]_+,\quad t_0 = \max(t, u'),\quad w' = \max(w, t_0, 2u'),\quad t' = \max(t_0, w' - u'),\quad d' = \max(d, t')
\]
lies in $\mathcal{C}$ and dominates $(d, t, u, w)$ coordinatewise.
\end{lemma}

\begin{proof}
Closure under $\max$ is immediate from~\eqref{eq:chamber}. For $\Env_4$, we have $u' \ge 0$, $t' \ge t_0 \ge u'$, $d' \ge t'$, $w' \ge 2u'$, and $w' \le t' + u'$ by $t' \ge w' - u'$; moreover $t' \le w'$ holds in both branches of $t' = \max(t_0, w' - u')$ since $t_0 \le w'$ and $u' \ge 0$. Coordinatewise domination holds at each step.
\end{proof}

\subsection{Bezoutian Separation and Static Differential Recurrence}

\begin{proposition}[Clipped Bezoutian Separation]
\label{prop:bezoutian}
Suppose three polynomials $f_1, f_2, f_3$ in $K_X[z, Y, Z, E]$ of jet caps $p, q, C_0 \in \mathcal{C}$ isolate a geometric jet point over $K_X(z)$. Then their divided-difference determinant $\det(\Delta_j f_i)$ in $(Y, Z, E)$ and $(Y', Z', E')$ has combined support contained in
\[
  L_0 = p + q + C_0 - (3, 2, 1, 3),
\]
so its restriction to $(Y, Z, E)$ fits inside $\Env_4(L_0)$ and separates even nonreduced isolated points. Moreover, for every occurring positive-order jet monomial $Z^j E^l$ in $\Pi(\Env_4(L_0))$, the allowed $Y$-powers are exactly $0, \dots, (\Env_4(L_0))_1 - (j + l)$.
\end{proposition}

\begin{proof}
Dividing by $Y - Y'$, $Z - Z'$, and $E - E'$ across the three columns removes $(1, 0, 0, 0)$, $(1, 1, 0, 1)$, and $(1, 1, 1, 2)$ from the combined $(d, t, u, w)$ bounds, summing to $(3, 2, 1, 3)$. Extracting a linear functional in $(Y', Z', E')$ cannot raise any of the four forms on $(Y, Z, E)$. The final assertion holds because the $Y$-exponent $i$ enters only the first inequality $i + (j + l) \le d$ of~\eqref{eq:four_caps}.
\end{proof}

\begin{proposition}[Clipped Static Positive-$E$ Charge]
\label{prop:static4}
Let $R \in K_X[Y, Z, E]$ be a static irreducible positive-$E$ factor of four-cap $P = (d, t, u, w) \in \mathcal{C}$ whose primitive $X$-representative has weight below $Q$, and let $k < Q$ bound decoder degrees. With
\[
  C = \max\Bigl\{4k,\; 2 + \Bigl\lceil \frac{2k(n - T)}{T - k} \Bigr\rceil\Bigr\}, \qquad c_s = (k + 1) C,
\]
the number of assigned shifts on $R = 0$ is at most $c_s J_4(P)$. Consequently, all static positive-$E$ factors of a symmetric donor of cap $C$ cost at most $c_s J_4(C)$ in aggregate, and a static primary factor of cap $s$ costs at most $c_s M_4(s, p_0, p_0)$.
\end{proposition}

\begin{proof}
Follow Proposition~\ref{prop:static_desc}. On any prime curve inside $R = 0$, take partials until a vanishing equation $R'$ has active jet order $h \in \{1, 2\}$ and nonzero separant $S = R'_{Y_h}$ ($h = 0$ yields at most one shift by injectivity). In ordinary jet coordinates $(Y_0, Y_1, Y_2) = (Y, Z, 2E)$, set $D_h = \partial_X + \sum_{j < h} Y_{j+1} \partial_{Y_j}$, $B_1 = -D_h R'$, $V = S D_h + B_1 \partial_{Y_h}$, and $B_{i+1} = S V B_i - (2i - 1) B_i V S$. In the fourth index $j + 2l$, $S$ fits $w - h$, $B_1$ fits $w + 1$, and $V$ adds at most $w - h + 1$, so each recurrence step adds at most $2w - 2h + 1 \le 2w$. Every $B_i$ therefore fits $2i P$, and clearing denominators in Taylor evaluations through order $k$ fits $2k P$. Curve descent costs at most $C$ per $P$-degree, and surface descent on $R = 0$ yields $(C + 1 + 4(C - 2)) J_4(P) \le c_s J_4(P)$. Superadditivity of $J_4$ follows from Theorem~\ref{thm:clipped}.
\end{proof}

\section{Branchwise Contact and Word-Adapted Shifted Basis}
\label{sec:contact}

To price persistent curves $\Gamma_3$ on the Stretch route, we need a sharper uniform bound on the number of rational shifts carried by an isolated jet curve of separating degree $a$. Earlier Hodge-projection proofs gave $11 a$ because they suffered three avoidable losses: they required $2\ell_i < Q$ instead of testing inseparable contact branchwise; they discarded all ramified fibers even in the large-different regime; and they bounded the degree of the separating system on a graph by $k L_1$, ignoring the $T$ ordinary matches with the received word $w$. Removing all three losses lowers the uniform multiplier from $11$ to $\max\{89/10, 4(1 + \epsilon)/\epsilon^2\}$.

\begin{theorem}[Improved Isolated-Jet Multiplier]
\label{thm:contact}
Write $p = Q$ and work over $C = \overline{\F}_p$. Suppose a generic jet point is isolated with field degree $d < p$ over $C(X, z)$ and nonconstant value $Y$ over $C(X)$. Let $\mathcal{S}$ be a monomial separating system of degree $a$ on the generic $X$-fiber containing $1, Y$, spanning the point field over $C(X, z)$, and obeying Proposition~\ref{prop:bezoutian}: for every occurring positive-order jet monomial of degree $j \le L_2 \le L_1$, its $Y$-multipliers are precisely $Y^0, \dots, Y^{L_1 - j}$. Suppose $M$ distinct shifts inject into polynomials of degree at most $k < T$ matching one fixed word $w$ on at least $T$ of $n$ nodes, with $0 < n + k - 2T \le k$, $7(T - k) > n$, and
\begin{equation}
  c = \frac{129}{500}, \qquad
  \lambda = (n + k - 2T)(L_1 - L_2) + k L_2, \qquad
  \epsilon = 1 - \frac{2\lambda}{c p} > 0.
  \label{eq:contact_params}
\end{equation}
Then
\begin{equation}
  M \le \kappa a, \qquad
  \kappa = \max\left\{ \frac{89}{10},\; \frac{4(1 + \epsilon)}{\epsilon^2} \right\}.
  \label{eq:contact_kappa}
\end{equation}
\end{theorem}

\begin{proof}
Let $S$ be the minimal resolution of the finite normalization of $\PP^1_X \times \PP^1_z$ in the point field, with fibers $A, B$ ($AB = d$, $A^2 = B^2 = 0$), effective nef different $R = K_S + 2A + 2B$, and invariants $H = RA$, $G = RB$. By Proposition~\ref{prop:hodge}, $H \le 2a$ and shifts without a $C(X)$-rational lift number at most $c_{\mathrm{missing}} \le a - H/2$.

If $G = 0$, Hurwitz's formula forces $d = 1$, so $Y(X, z)$ has $z$-degree at most $a$. At each node $x \in \cD$, letting $c_x$ be the number of shifts matching $w_x$, either $Y(x, z) \not\equiv w_x$ ($c_x \le a$) or $Y(x, z) \equiv w_x$ ($M - c_x \le a$, the pole count at $x$). In either case $c_x(M - c_x) \le a(M - a)$ for $M \ge 2a$. Counting distinct shift pairs matching at $x$ yields $M(M - 1)(T - k) \le \sum_{x \in \cD} c_x(M - c_x) \le n a(M - a)$. If $M \ge 6a + 1$, then $M(M - 1)/(a(M - a)) \ge 7 > n/(T - k)$, impossible; hence $M \le 6a < (89/10)a$.

Assume $G > 0$. Each rational lift defines a smooth graph $C_i \cong \PP^1_X$, pairwise disjoint for distinct shifts, with $\ell_i = R C_i = -C_i^2$ by adjunction. Negating intersection on $\{A, B\}^\perp$ gives a positive-semidefinite form in which $v_i = C_i - B/d$ are mutually orthogonal with $\|v_i\|^2 = \ell_i$. Moreover $\ell_i \ge 1$ (even if $C_i \subset \Supp(R)$): otherwise Cauchy--Schwarz against $R^\perp$ would give $0 = \ell_i - G/d = -G/d$.

\medskip\noindent\textbf{Case~1: Small different ($0 < G/d \le c p$).}
Discard all fibers ramified on any sheet over $z$, at cost at most $H_v = E A$, where $R = R_h + E$ splits $R$ into horizontal ($R_h = \sum_j m_j D_j$, $m_j \ge 1$) and vertical ($E$) parts over $\PP^1_z$. Put $D = \sum_j D_j$. Call a retained unramified graph $C_i$ \emph{exceptional} if some formal horizontal branch of $R_h$ meets $C_i$ with contact $e$ obeying $e + \ell_i \ge p$.

On all non-exceptional retained graphs $C_i$, we have
\begin{equation}
  \sum_i E C_i \le D E, \qquad
  \sum_i D_j C_i \le D_j (R + D) \quad \text{for every } j.
  \label{eq:branch_contact}
\end{equation}
The first inequality is Proposition~\ref{prop:hodge}(b). For the second, separable primes and singular formal branches ($a \ge 2$) need no size guard. On a smooth inseparable branch $u = \psi(x) = x^e(w_0 + \dots)$ ($w_0 \ne 0$) meeting $u = 0$ with $z - z_i = \Phi(x, u)$, the linear coefficient $\Phi_u(x, 0)$ is the restricted Jacobian, of $x$-order at most $\ell_i$. Setting $u = x^e w$ produces lowest $x$-term $x^q \phi(w)$ with
\[
  0 < q \le e + \ell_i < p, \qquad \phi(0) = 0, \qquad \deg \phi \le q < p.
\]
This single inequality $e + \ell_i < p$ suffices for the initial-form argument of Proposition~\ref{prop:hodge}(b) (replacing $2\ell_i < p$): inseparability forces $\phi(w_0) = 0$, $\deg \phi < p$ keeps $\phi'(w) \ne 0$ in characteristic $p$, and any other horizontal branch of contact $< e$ contributes a constant initial form, forcing another horizontal branch to meet $u = \psi(x)$ with intersection $\ge e$.

Every horizontal prime satisfies $D_j(R + D) \ge R D_j + D_j^2 = (2 p_a(D_j) - 2) + 2 A D_j + 2 B D_j \ge 0$ since $B D_j \ge 1$. Because $R_h - D \ge 0$, $E D \ge 0$, and $R$ is nef, $(R_h - D)(R + D) \ge 0$ yields $D^2 \le R_h R - E D \le R^2$ and $R D \le R^2$. Writing $U = \sum_i R C_i$ and $U_D = \sum_i D C_i$ over the $N_0$ non-exceptional graphs, \eqref{eq:branch_contact} gives $U \le R^2 + R D$ and $U_D \le R D + D^2$. Set $\alpha = 69/20$, $s = \alpha + 1 = 89/20$, $L_{\mathrm{div}} = \alpha R + D$, and $U_L = \alpha U + U_D$. Then
\begin{equation}
  L_{\mathrm{div}}^2 - 2 U_L - U
  \ge (\alpha^2 - 2\alpha - 1) R^2 - 3 R D - D^2
  \ge (\alpha^2 - 2\alpha - 5) R^2 = \frac{1}{400} R^2 \ge 0.
  \label{eq:Lsq_bound}
\end{equation}
Let $x = L_{\mathrm{div}} B / d \in (0, s c p]$. On any exceptional unramified graph $C_i$ with witnessing branch contact $e$, we have $\ell_i \ge e$, $D C_i \ge e$, and $e + \ell_i \ge p$, forcing $\ell_i \ge p/2$ and
\[
  L_{\mathrm{div}} C_i \ge \alpha \ell_i + [p - \ell_i]_+ > x.
\]
The function $((\alpha - 1)t + p - x)/\sqrt{t}$ increases on $[p/2, p]$ (as $(\alpha - 1)t \ge 1.225 p > p - x$), and $(\alpha t - x)/\sqrt{t}$ increases on $[p, \infty)$. Evaluating at $t = p/2$ with $y = s p/(2x) \ge 1/(2c) > 1$ gives
\[
  \frac{(L_{\mathrm{div}} C_i - x)^2}{\ell_i x}
  \ge s \frac{(y - 1)^2}{y}
  \ge 2 + 2c\left(s\Bigl(\frac{1}{2c} - 1\Bigr)^2 - \frac{1}{c}\right)
  = 2 + 2c \cdot \frac{13049}{332820} > 2.
\]
Projecting $L_{\mathrm{div}}^\perp$ off the orthogonal exceptional graphs removes squared norm $D_1 \ge 2 x N_{\mathrm{exc}}$ from $\|L_{\mathrm{div}}^\perp\|^2 = 2 x L_{\mathrm{div}} A - L_{\mathrm{div}}^2$. For the $N_0$ remaining graphs, Cauchy--Schwarz (and $2 U_L \le L_{\mathrm{div}}^2 \le 2 x L_{\mathrm{div}} A - D_1$ when $N_0 x \le U_L$) yields
\[
  N_0 x \le U_L + \sqrt{U\bigl(2 x L_{\mathrm{div}} A - L_{\mathrm{div}}^2 - D_1\bigr)}
  \le x L_{\mathrm{div}} A - \frac{D_1}{2}
\]
by~\eqref{eq:Lsq_bound}. Dividing by $x$ gives $N_0 + N_{\mathrm{exc}} \le L_{\mathrm{div}} A \le s H - H_v$; adding $H_v$ and $c_{\mathrm{missing}} \le a - H/2$ gives $M \le (s - 1/2)H + a \le 2s a = (89/10)a$.

\medskip\noindent\textbf{Step~2: Word-adapted shifted basis.}
Assume $M \ge 2$. Let $w(X) \in C[X]$ interpolate $w$ on $\cD$. In the rank-$2$ $C[X]$-module of forms $A(X) Y + B(X)$ vanishing at all $(x, w(x))$ ($x \in \cD$), start with $(1, -w(X))$ and $(0, Z_{\cD}(X))$, assign row degree $d_i = \max(\deg A_i + k, \deg B_i)$, and reduce dependent leading vectors of $(X^k A_i, B_i)$ by monomial multiples of the shorter row. At termination $d_1 + d_2 = n + k$. Neither row can have $d_i < T$: otherwise $A_i f + B_i$ would vanish on $\ge T$ matches of both distinct degree-$\le k$ decoders, forcing $A_i f_1 + B_i = A_i f_2 + B_i = 0$ and thus $A_i = B_i = 0$. Hence $T \le d_1, d_2 \le n + k - T$.

Put $W_1 = A_1 Y + B_1$ and $W_2 = A_2 Y + B_2$. For each occurring positive-order jet monomial $m$ of degree $j \le L_2$ in $\mathcal{S}$, replace $\{m Y^i : 0 \le i \le L_1 - j\}$ by
\begin{equation}
  m \, W_1^r \, W_2^{L_1 - L_2 - r} \, Y^i \qquad (0 \le r \le L_1 - L_2,\quad 0 \le i \le L_2 - j).
  \label{eq:shifted_basis}
\end{equation}
Since $\det\binom{A_1\ B_1}{A_2\ B_2} = c_0 Z_{\cD} \ne 0$ in $C(X)$, the new system $\mathcal{S}'$ has the exact same $C(X)$-span as $\mathcal{S}$, preserving both field spanning over $C(X, z)$ and generic $X$-fiber degree $a$. Letting $\Delta$ be the divisor of maximal poles of $\mathcal{S}'$ on the generic $z$-fiber $B_{\mathrm{gen}}$ (allowing negative coefficients at common zeros) of degree $b_0$, $d$ independent elements of $\mathcal{S}'$ inject $\cO_{\PP^1_X}^{\oplus d} \hookrightarrow \pi_* \cO_{B_{\mathrm{gen}}}(\Delta)$, forcing $b_0 - G/2 \ge 0$, i.e., $G \le 2 b_0$.

On any selected graph $C_i$ with decoder $f$ matching $w$ on $I_f$ ($|I_f| \ge T$), not all entries of $\mathcal{S}'$ vanish identically (since $1 \in \operatorname{span}_{C(X)} \mathcal{S}'$). Every entry of~\eqref{eq:shifted_basis} contains the same count $L_1 - L_2$ of $W$-factors, so $Z_{I_f}^{L_1 - L_2}$ divides every entry while total $X$-degree is at most $(n + k - T)(L_1 - L_2) + k L_2$. Cancelling $Z_{I_f}^{L_1 - L_2}$ bounds the graph projective degree by $(n + k - 2T)(L_1 - L_2) + k L_2 = \lambda$.

\medskip\noindent\textbf{Case~2: Large different ($x = G/d > c p$).}
Keep \emph{all} $N$ rational lifts (including ramified graphs, which still satisfy $\ell_i = R C_i = -C_i^2 \ge 1$). Put $l = \frac{1}{N} \sum_{i=1}^N \ell_i$ and $y = b_0/d \ge x/2 > c p / 2$, so $y - \lambda > \epsilon y$. Projecting $R^\perp$ onto $\sum v_i$ gives $N^2(x - l)^2 \le 2 H x N l$. Removing fixed divisors of $\mathcal{S}'$ leaves a mobile system $D_0$ ($D_0 A \le a$, $D_0 B \le d y$); resolving its base points with multiplicities $b_j$ and setting $B_0 = \sum b_j^2$ gives $B_0 \le D_0^2 \le 2 a y$, $\|D_0^\perp\|^2 \le 2 a y - B_0$, and $\sum_i D_0 C_i \le N \lambda + B_0$ (disjoint smooth graphs meet each center at most once). Projecting $D_0^\perp$ onto $\sum v_i$ gives
\[
  N \epsilon y \le N(y - \lambda) \le B_0 + \sqrt{(2 a y - B_0) N l}.
\]
If $N l < 8 a y$, AM--GM gives $N \epsilon y < 4 a y$, so $N + c_{\mathrm{missing}} \le (4/\epsilon + 1)a \le 4 a(1 + \epsilon)/\epsilon^2$. Otherwise the right-hand side decreases in $B_0$ and peaks at $B_0 = 0$, yielding $N \le 4 a u / \epsilon^2$ where $u = l/x$. Setting $v = H/(2a) \in [0, 1]$, $N(1 - u)^2 \le 4 a v u$. Splitting at $u = 1 + \epsilon\sqrt{v}$ yields $N + c_{\mathrm{missing}} \le a\bigl(4(1 + \epsilon\sqrt{v})/\epsilon^2 + 1 - v\bigr) \le 4 a(1 + \epsilon)/\epsilon^2$ in both cases.
\end{proof}

\begin{corollary}[Projected Value Equations]
\label{cor:projected}
For a projected irreducible value equation $F(X, z, Y) = 0$ of $Y$-degree $d \ge 3$ and $z$-height $h$, if $0 < G \le c p d$ (in particular $4G \le p d$), then $M \le (89/10)(d - 1)h$.
\end{corollary}

\begin{proof}
Replace $c_{\mathrm{missing}} \le a - H/2$ in Case~1 by the discriminant bound $c_0 + H - H_v \le (2d - 2)h$ of Proposition~\ref{prop:hodge}(a), yielding $M \le s(2d - 2)h = (89/10)(d - 1)h$.
\end{proof}

\section{Index-2 Differential Contact and Constrained Adaptive Quotients}
\label{sec:quotient}

After the one-pole transport ladder of Section~\ref{sec:assembly}, any surviving irreducible moving prime $\theta(X, z, Y, Z, E)$ has positive $E$-degree $h \ge 1$ and compact degree caps (at most $(26, 8, 3)$ on the Core route and $(33, 12, 4)$ on the Stretch route). To cut $\theta$ properly by a fresh one-pole donor $M \notin (\theta)$, we adapt the ordinary vanishing orders to the local free-jet contact orders $v_x$ of $\theta$.

A plain supporting-line bound already handles the Core route with zero scalar exceptions, yet at $T = 179{,}300$ the low-degree index-$2$ profiles $(d, 2, 1)$ with $d \in \{3, 4, 5\}$ remain tight because they can concentrate high contact orders across many sites without incurring large weight. The remedy is a characteristic-free local contact law showing that every high-contact site forces vanishing of a specific $Y$-derivative combination $F_i = \partial_q^{[i]} A + \partial_q^{[i-1]} C$ of the leading coefficients of $\theta$, bounding the sum of contact orders globally outside at most one scalar identity.

\subsection{A Sharp Characteristic-Free Contact Law at Index 2}

Fix an ordinary site $(x, y)$ and put $t = X - x$, $q = Y - y$. Along a formal matched jet expansion $Y(x + t) = y + \sum_{r \ge 1} u_r t^r$ with algebraically independent constants $u_1, u_2, \dots$, we have $Z(t) = \sum_{r \ge 1} r u_r t^{r-1}$, $E(t) = \sum_{r \ge 2} \binom{r}{2} u_r t^{r-2}$, and the exact characteristic-free identity
\begin{equation}
  q(t) - t Z(t) + t^2 E(t)
  = \sum_{r \ge 3} \binom{r - 1}{2} u_r t^r
  = t^3\bigl(u_3 + 3 u_4 t + \dots\bigr)
  = t^3 R(t).
  \label{eq:free_jet_id}
\end{equation}
Because $Z(0) = u_1$, $E(0) = u_2$, and $R(0) = u_3$ are algebraically independent, the lowest $t$-power of $\theta(t, q(t), Z(t), E(t))$ equals the lowest $t$-power $v$ of $\theta(t, t Z - t^2 E + t^3 R, Z, E)$ in independent indeterminates $Z, E, R$.

\begin{theorem}[Sharp Index-$2$ Differential Contact Law]
\label{thm:index2}
Work over any field and write
\[
  \theta = A(t, q) E + C(t, q) Z^2 + D(t, q) Z + B(t, q),
\]
where coefficients may also depend on free parameters. Let $v = \ord_t \theta(t, t Z - t^2 E + t^3 R, Z, E)$ be the free ordinary contact order. For each integer $i \ge 1$, put
\[
  F_i = \partial_q^{[i]} A + \partial_q^{[i - 1]} C, \qquad
  \psi(s) = \max\bigl\{0,\; s - 1,\; \min(2, s)\bigr\}.
\]
The following local and global consequences hold:
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item \emph{Local order.} One has $\ord_{(t, q)} F_i \ge \psi(v - i)$, so $F_i$ vanishes to order at least $\psi(v - i)$ along every matched graph at $(x, y)$. Up to scaling, $F_i$ is the unique linear combination of $\partial_q^{[i]} A$ and $\partial_q^{[i-1]} C$ guaranteeing order~$2$ at $v = i + 2$, and this bound is sharp for primitive irreducible moving equations whenever $v$ is below the characteristic.
  \item \emph{Global dichotomy.} Suppose $\theta$ is primitive in $X$ of weight $H$ for weights $(1, 0, k, k - 1, k - 2)$, caps $(d, r, h, a) = (d, 2, 1, a)$ with $1 \le a < Q$, marked-root free orders $\nu_\alpha$ at first-pole roots of multiplicities $e_\alpha$ ($\sum e_\alpha = m$), and $\lambda = H - \sum_\alpha [\nu_\alpha - e_\alpha - 2]_+$. Outside at most one scalar-identity exception costing at most $a + Q d$ shifts:
  \begin{itemize}[itemsep=1pt]
    \item If $F_i \not\equiv 0$, every remaining assignment with $T$-match set $I \subseteq \cD$ obeys
    \begin{equation}
      \sum_{x \in I} \psi(v_x - i) \le \lambda - (i + 1)k + 2 + i m.
      \label{eq:dich_nonzero}
    \end{equation}
    \item If $F_i \equiv 0$ and $\deg_Y A \le i + 2 < Q$ with $A \not\equiv 0$, then $(X - x) \mid A$ at every site with $v_x \ge i + 2$ (even outside $I$), and every remaining assignment obeys
    \begin{equation}
      \sum_{x \in I} [v_x - 1]_+ + \#\{x \in \cD \setminus I : v_x \ge i + 2\} \le \lambda - k + 2.
      \label{eq:dich_zero}
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{(a)} Substitute $Z = V + t E - t^2 R$, reducing $q = t Z - t^2 E + t^3 R$ to $q = t V$. Expanding in $(E, R)$ yields coefficients $t^2 C(t, t V)$ on $E^2$, $A(t, t V) + t(2 V C + D)$ on $E$, and $-t^2(2 V C + D)$ on $R$. Independence of $V$ forces $\ord_{(t, q)} C \ge v - 2$ and $\ord_{(t, q)} A \ge v - 1$, hence $\ord_{(t, q)} F_i \ge v - i - 1$.

Write $A = \sum a_{sl} t^s q^l$, $C = \sum c_{sl} t^s q^l$, $D = \sum d_{sl} t^s q^l$, and set $R = 0$ in $q = t Z - t^2 E$. Extracting $[t^l Z^{l+2}]$ and $[t^l Z^l E]$ recursively yields $c_{0l} = 0$ and $a_{0l} - (l - 1) c_{0, l-1} = 0$, so $c_{0l} = a_{0l} = 0$ for all $l < v$. Thus the constant term of $F_i$ vanishes when $v \ge i + 1$ and its $q$-coefficient vanishes when $v \ge i + 2$. Extracting $[t^i Z^{i+1}]$ and $[t^{i+1} Z^i E]$ gives
\[
  c_{1, i-1} + d_{0, i} = 0, \qquad
  a_{1, i} - (i - 1) c_{1, i-1} - i d_{0, i} = 0,
\]
whence $a_{1, i} + c_{1, i-1} = 0$ over $\Z$, killing the $t$-coefficient of $F_i$ for $v \ge i + 2$ and proving $\ord_{(t, q)} F_i \ge \psi(v - i)$.

For uniqueness, $\theta = q^{i-1}(q Z - t Z^2 + t q E) + t^{i+2} z$ has exact free order $i + 2$, while $\partial_q^{[i]} A = t$ and $\partial_q^{[i-1]} C = -t$, forcing equal coefficients in every characteristic. For sharpness, $\theta = t^{v-i-3} q^i(q - t Z + t^2 E) + q^v + t^v z$ has contact $v \ge i + 3$ and $F_i = t^{v-i-1}$, while $q^v E + t^v z$ attains $F_i = \binom{v}{i} q^{v - i}$ at $v \in \{i + 1, i + 2\}$. Every example is linear in $z$ with coprime coefficients, hence primitive and irreducible.

\medskip\noindent\textbf{(b)} At a first-pole marked root of multiplicity $e$ with local lift $c(t)$, substituting $Y = c + t^e q_0$ and its product-rule jets makes the free coefficients of $q_2$ and $q_1^2$ equal to $t^e A(t, c + t^e q_0)$ and $t^{2e} C(t, c + t^e q_0)$ in $K[q_0][[t]]$. Taking $\partial_{q_0}^{[i]}$ and $\partial_{q_0}^{[i-1]}$ produces $t^{(i+1)e} F_i(t, c + t^e q_0)$, divisible by $t^\nu$, so $\ord_t F_i(t, f(t)) \ge [\nu - (i + 1)e]_+$ on every witness $f \equiv c \pmod{t^e}$. Root by root, $[\nu - (i + 1)e]_+ \ge [\nu - e - 2]_+ - i e$, so summing over all marked roots yields $\sum_\alpha [\nu_\alpha - (i + 1)e_\alpha]_+ \ge H - \lambda - i m$.

Since $A$ multiplies $E$ (weight $k - 2$) and $C$ multiplies $Z^2$ (weight $2k - 2$), $F_i$ has weight at most $H - (i + 1)k + 2$, $z$-degree $\le a < Q$, and $Y$-degree $\le d$. If $F_i \not\equiv 0$, excluding $F_i(X, z, f) = 0$ bounds the sum of ordinary and marked vanishing orders by the weight, giving~\eqref{eq:dich_nonzero}. If $F_i \equiv 0$, then at any site with $v_x \ge i + 2$, the $q^2$-coefficient of $F_i = 0$ gives $\binom{i+2}{i} a_{0, i+2} + \binom{i+1}{i-1} c_{0, i+1} = 0$. Since $c_{0, i+1} = 0$ and $\binom{i+2}{i}$ is invertible modulo $Q$, $a_{0, i+2} = 0$; combined with $a_{0l} = 0$ ($l < i + 2$) and $\deg_Y A \le i + 2$, this forces $(X - x) \mid A$ even outside $I$. Excluding $A(X, z, f) = 0$ yields~\eqref{eq:dich_zero}.

Finally, to bound the excluded scalar identity $P_{\mathrm{sc}} \in \{F_i, A\}$ (fixed before specializing $z$, with $\deg_z P_{\mathrm{sc}} \le a < Q$ and $\deg_Y P_{\mathrm{sc}} \le d$), translate by the second-pole lift at any marked root of $J_2$, strip its common local $s$-power over $F[z, W]$ before specialization, and substitute the nonconstant M\"obius initial value $W = R(v)$. Clearing the denominator gives a nonzero bivariate polynomial of bidegree $\le (a, d)$ in $(z, v)$; since $a < Q$, substituting $v = z^Q$ leaves distinct exponents $r + Q s$ and thus at most $a + Q d$ roots.
\end{proof}

\subsection{The Constrained Adaptive One-Pole Quotient}

Take a terminal irreducible moving prime $\theta$ with caps $(d, r, h, a)$ ($h \ge 1$, $1 \le a \le a_+ < Q$) and weight $H$. Primitivity and jet inversion give $\nu_\alpha \le e_\alpha d + r$ and $v_x \le d + r$. Since differentiating $\theta$ in $z$ preserves $v_x$ and loses at most $e_\alpha + 2$ at marked roots, any shift with $\sum_{x \in I} v_x > \lambda = H - \sum_\alpha [\nu_\alpha - e_\alpha - 2]_+$ forces $\theta_z = 0$ identically and is assigned to $(\theta, \theta_z)$. Every remaining shift satisfies
\begin{equation}
  \max\bigl(0,\; b d - r - (d + r) m_+\bigr) \le \lambda \le H, \qquad
  \sum_{x \in I} v_x \le \lambda.
  \label{eq:lambda_range}
\end{equation}

Notice that when $(r, h) = (2, 1)$ and $d = 4$, we have $\deg_Y A \le d - 1 = 3 \le i + 2$ for \emph{both} $i = 1$ and $i = 2$. On the top three Stretch windows ($m \in [3051, 3499]$), applying Theorem~\ref{thm:index2}(b) at $i = 2$ to $d = 4$ as well as $d = 5$ unlocks the sharper second-order split charge rule below, at the tiny price of paying the scalar-exception allowance twice on those three windows so both $i \in \{1, 2\}$ remain covered simultaneously.

Fix integer parameters $s, c \ge 0$ and one-pole triangular support caps $(D, w, u, A_M)$ with $D \ge d$, $w \ge r$, $u \ge h$, $A_M \ge a_+$, $L = D + w$, $W = s T - c \lambda$, $p = A_M + 1$, and $p' = p - a$. Write $R, N, I_0, J_{\mathrm{sq}}$ for the monomial count and sums of $q$, derivative index, and $q^2$ on $(D, w, u)$, write $C(\ell)$ for the ordinary free-jet rank of depth $\ell$ (Proposition~\ref{prop:ranks}), and use primes for $(D - d, w - r, u - h)$. Set $f_a(v) = p C(s - c v) - p' C'(s - (c + 1) v)$ ($0 \le v \le d + r$),
\[
  \Psi = \max\Bigl\{0,\; D(L R - N) - (D - d)\bigl((L - d - r) R' - N'\bigr),\; J_{\mathrm{sq}} - (p - a_+) R'\Bigr\},
\]
and $\mathcal{B}(\lambda) = (i_* + 1)(w - r + 1 - i_*) \sum_{q=0}^{D-d} [(b + m_-)q + \lambda - W + (d + r - L) m_-]_+$ with $i_* = \min(u - h, \lfloor (w - r)/2 \rfloor)$.

\begin{theorem}[Constrained Adaptive One-Pole Quotient]
\label{thm:quotient}
Fix a profile $(d, r, h)$ and an interval $[\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}]$ on which $W > 0$ and $W + m_+ L + H_{\max} < Q$. Let $\mathcal{C}_a(\lambda)$ upper-bound $\sum_{x \in \cD} f_a(v_x)$ by one of three rules fixed across $[\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}]$ at each endpoint $a \in \{1, a_+\}$:
\begin{enumerate}[label=(\roman*),itemsep=2pt]
  \item \emph{Supporting line (Core and Stretch).} Fix $\rho_a \ge 0$, put $M_O = \max_v f_a(v)$ and $M_I = \max_v(f_a(v) - \rho_a v)$, and take $\mathcal{C}_a(\lambda) = (n - T) M_O + T M_I + \rho_a \lambda$.
  \item \emph{First-order scalar test at $h = 1, r = 2, d \le 4$ (Stretch).} With $\rho_a = 0$, $M_0 = \max_v f_a(v)$, $n - T + m_+ \le b$, and $\eta = \min\{M_0 - \max_{v < 3} f_a(v),\; \lfloor(M_0 - \max(f_a(0), f_a(1)))/2\rfloor,\; M_0 - f_a(2)\} \ge 0$, take $\mathcal{C}_a(\lambda) = n M_0 + \eta([\lambda - b + 2]_+ - n - T)$ by Theorem~\ref{thm:index2}(b) at $i = 1$.
  \item \emph{Second-order split scalar test at $h = 1, r = 2, d \in \{4, 5\}$ (Stretch).} With $\rho_a = 0$, $g_v = M_0 - f_a(v)$, $J_a = p N - p' N'$, $\eta_A = \min\{\min_{v < 4} g_v, \lfloor g_0/3 \rfloor, \lfloor g_1/3 \rfloor, \lfloor g_2/2 \rfloor, g_3\}$, and $\eta_F = \min\{\min_{v < 3} \lfloor g_v/2 \rfloor, g_3\}$, whenever $3 \eta_F \le J_a$ take
  \[
    \mathcal{C}_a(\lambda) = n M_0 + \max\Bigl\{\eta_A\bigl([\lambda - b + 2]_+ - n - 2T\bigr),\; \eta_F\bigl([\lambda - 3b + 2 - m_-]_+ - 2T\bigr)\Bigr\},
  \]
  by Theorem~\ref{thm:index2}(b) at $i = 2$, absorbing $3\eta_F(m - m')$ into $(m - m') J_a$.
\end{enumerate}
Set $\mathcal{K}_a(\lambda) = \lfloor [b d + m_- - r - \lambda]_+ J_a / d \rfloor$ when $T < 179{,}437$ and $(d, r, h) = (7, 2, 1)$, and $\mathcal{K}_a(\lambda) = 0$ otherwise (splitting $[\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}]$ at $b d + m_- - r$). If at all four corners $(a, \lambda) \in \{1, a_+\} \times \{\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}\}$,
\begin{equation}
  p(W R - b N + I_0) - p'\bigl((W - \lambda + 3 m_+) R' - b N' + I'_0 + \mathcal{B}(\lambda)\bigr)
  - m_+ \Psi - \mathcal{C}_a(\lambda) + \mathcal{K}_a(\lambda) > 0,
  \label{eq:quot_sign}
\end{equation}
then for all $a \in [1, a_+]$ and $\lambda \in [\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}]$ there exists a nonzero one-pole donor $M \notin (\theta)$ of caps $(D, w, u, A_M)$ vanishing on every surviving assignment of~\eqref{eq:lambda_range} (outside the scalar exception of Theorem~\ref{thm:index2}(b) when rules~(ii) or~(iii) are active).
\end{theorem}

\begin{proof}
At fixed $(a, \lambda)$, the dimension count of Proposition~\ref{prop:plucker} (including the direct repeated-pole lower Smith rank, where $p' R' \sum_{e_\alpha \ge 2} e_\alpha$ cancels against $\sum_\alpha \nu_\alpha - H \le -\lambda + 3m - \sum_{e_\alpha \ge 2} e_\alpha$) gives surplus at least the left-hand side of~\eqref{eq:quot_sign} before subtracting $\mathcal{K}_a(\lambda)$, plus $(m - m') J_a \ge 0$. In rule~(iii), $\deg_Y A \le d - 1 \le 4 = i + 2$ holds for both $d = 4$ and $d = 5$, and $3\eta_F \le J_a$ with $m \ge m_-$ ensures $\eta_F[\lambda - 3b + 2 - m + 3(m - m')]_+ - J_a(m - m') \le \eta_F[\lambda - 3b + 2 - m_-]_+$. At $(7, 2, 1)$, $\nu_\alpha \le e_\alpha d + 2$ gives $\lambda \ge b d - 2 + m - d(m - m')$, so $(m - m') J_a \ge \mathcal{K}_a(\lambda)$.

At fixed $a$, all unmaximized terms and the unrounded kink are affine on each split interval while $\mathcal{B}$ and $\mathcal{C}_a$ are convex, so strict positivity at $\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}$ propagates to $[\lambda_{\mathrm{lo}}, \lambda_{\mathrm{hi}}]$. For intermediate $a = (1 - \tau) \cdot 1 + \tau a_+$, the \emph{actual} ordinary sum $\sum_{x \in \cD} f_a(v_x)$ and retained term $(m - m') J_a$ are affine in $a$ while $\Psi$ is a uniform upper bound, so the convex combination of the endpoint bounds establishes strictly positive dimension for every $a \in [1, a_+]$. By Gauss's lemma, a nonzero quotient element lifts to $M \notin (\theta)$ vanishing on all surviving assignments.
\end{proof}

Summing over all distinct terminal primes dividing the ladder's surviving product ($a_+ \le 500$, total degree $\le 33$ on the Stretch route) bounds their combined scalar-exception charge by $500 + 33 Q = 70{,}313{,}312{,}789$ when each profile invokes at most one index $i$, and by twice that amount ($140{,}626{,}625{,}578$) on windows $[3051, 3499]$ where $d = 4$ may invoke both $i = 1$ and $i = 2$. The Core route uses rule~(i) exclusively and pays zero scalar exception charge.

\section{Reverse Cofactor Assignment at Stage 1}
\label{sec:reverse}

In a standard prefix-maximum accounting of the one-pole ladder, Stage~$1$ charges every primary prime against the full degree of the Stage-$1$ donor $H_1$. Yet every prime that survives past Stage~$1$ actually divides $H_1$ to multiplicity at least~$2$. Factoring out the square of those surviving primes leaves a dramatically smaller cofactor $P$ to cut every early prime; the only catch is ensuring that $P$ and $P_z$ still vanish on early assignments without inverting any separant at individual points.

Let $H_0^{\mathrm{p}}$ be the primary one-pole donor (cap $u_0 = (p_0, a_0)$), and let $H_1, \dots, H_N$ be the subsequent transport donors of depths $g_1, \dots, g_N$ with $g_1 = 1$. After removing fixed and static assignments first (Stage~$0$), factor
\begin{equation}
  D = \prod_{\theta:\;\theta^2 \mid H_1} \theta, \qquad H_1 = D^2 P
  \label{eq:D2P}
\end{equation}
in $K_X[z, Y, Z, E]$, where $D$ is the squarefree product of all moving primary primes $\theta \mid H_0^{\mathrm{p}}$ of positive $(Z, E)$-degree (including moving slope equations) whose square divides $H_1$.

\paragraph{Priority assignment and Stage-$2$ slope fallback.}
Assign shifts to primes dividing $D$ \emph{first}: whenever any $\theta \mid D$ vanishes identically in $K_X$ at an assigned jet, send that shift to Stage~$\ge 2$. On every remaining assignment, $D \ne 0$ in the field $K_X$. The two Stage-$1$ equations $H_1 = D^2 P = 0$ and $(H_1)_z = 2 D D_z P + D^2 P_z = 0$ therefore force
\[
  P = 0 \qquad \text{and} \qquad P_z = 0
\]
immediately, with zero pointwise separant inversion. Since an early prime $\theta \nmid D$ has $\ord_\theta(P) \in \{0, 1\}$, either $P$ cuts $\theta$ properly (when $\ord_\theta P = 0$), or $P_z \equiv \theta_z (P/\theta) \not\equiv 0 \pmod{\theta}$ cuts $\theta$ properly (when $\ord_\theta P = 1$, since $1 \le \deg_z \theta < Q$). Any $z$-only content stays inside $P$ or $P_z$ and is paid automatically by the $I_4(\cdot, y, J_0, J_0) \ge A d_\theta$ term of $O_0$.

Every moving slope prime $R \mid D$ ($\deg_E R = 0$, $\deg_Z R \ge 1$) is cut at Stage~$2$ by its total $X$-derivative $G_R = R_X + Z R_Y + 2 E R_Z$, which is coprime to $R$ since $1 \le \deg_Z R < Q$ gives $2 R_Z \not\equiv 0 \pmod{R}$. Each monomial of $G_R$ raises $(d, t, u, w)$ by at most $(0, 1, 1, 1)$ at unchanged $\deg_z$. Verifying $u_1^{\mathrm{jet}} + (0, 1, 1, 1) \le \mathrm{cap}(H_2)$ and $u_{1, 5} \le \deg_z H_2$ places $G_R$ inside the Stage-$2$ slot, leaving only positive-$E$ primes for Stages~$3, \dots, N$ and Section~\ref{sec:quotient}.

\paragraph{Chamber cofactor cap and bilinear bound.}
Let $X_* = (d_*, t_*, u_*, w_*) \in \mathcal{C}$ be the summed four-cap of the distinct primes dividing $D$. Additivity of weighted degrees on products gives $2 X_* \le q = \mathrm{cap}(H_1)$ and $X_* \le u_1^{\mathrm{jet}}$. Putting $(d', t', u', w') = q - 2 X_*$, both $P$ and $P_z$ fit inside the chamber cap
\begin{align*}
  \widehat{q}(X_*) &= (d',\, t'',\, u'',\, w''), &
  t'' &= \min(d', t', w'), \\
  u'' &= \min\bigl(u', t'', \lfloor w'/2 \rfloor\bigr), &
  w'' &= \min(w', t'' + u''),
\end{align*}
at parameter height $A = \deg_z H_1$. Holding comparison caps fixed at their unstripped Stage-$1$ values, the Stage-$1$ cascade price~\eqref{eq:cascade} is an exact bilinear form $\sum_{i,j=1}^5 A_{ij} x_i y_j$ in the actual prime cap $x$ and actual partner cap $y = (\widehat{q}(X_*), A)$.

Let $u_i \in \Z_{\ge 0}^5$ be the remaining five-cap after Stage~$i$, $b_i \in \Z_{\ge 0}^5$ the rounded axis prices ($b_0$ static), $c_i = \max_{0 \le r \le i} b_r$, and $B = C_{\mathrm{fix}} + c_1 \cdot u_0 + \sum_{i=2}^N (c_i - c_{i-1}) \cdot u_{i-1}$ the standard provisional bound. Write $J_{\mathrm{term}}(v) = \max_{\sum p \le v} \sum e(p)$ for the maximum terminal excess above $c_N$ over positive-$E$ profiles fitting $v$.

\begin{theorem}[Reverse Cofactor Assignment]
\label{thm:reverse}
For each chamber vector $X_* \in \mathcal{C}$ with $X_* \le u_1^{\mathrm{jet}}$, define
\[
  a_i(X_*) = \max\Bigl\{b_{0i},\; \sum_{j=1}^5 \lceil A_{ij} \rceil \, \bigl(\widehat{q}(X_*), A\bigr)_j\Bigr\}, \qquad
  p_j(x) = \sum_{i=2}^N (c_{ij} - c_{i-1, j}) \,[u_{i-1, j} - x]_+.
\]
Then the total number of assigned shifts across all primary factors (with arbitrary multiplicities in $H_0^{\mathrm{p}}$) is at most
\begin{equation}
\begin{aligned}
  \max_{X_* \in \mathcal{C},\; X_* \le u_1^{\mathrm{jet}}}
  \Bigl(\, B &+ J_{\mathrm{term}}\bigl(\min(u_N^{\mathrm{jet}}, X_*)\bigr)
  - \sum_{j=1}^4 p_j(X_{*, j}) \\
  &+ \sum_{j=1}^4 \bigl(a_j(X_*) - c_{1j}\bigr)(u_{0j} - X_{*, j})
  + [a_5(X_*) - c_{15}]_+ \, u_{05} \,\Bigr).
\end{aligned}
  \label{eq:reverse}
\end{equation}
\end{theorem}

\begin{proof}
Rounding $A_{ij} \le \lceil A_{ij} \rceil$ is valid even for the three negative diagonal entries ($A_{22}, A_{33}, A_{44}$) because all actual cap coordinates are nonnegative, and $a_i(X_*) \ge b_{0i} \ge 0$. Let $e \in \Z_{\ge 0}^5$ sum the distinct static and Stage-$1$ prime caps, let $\ell^{(k)}$ ($2 \le k \le N$) and $\ell^{(\infty)}$ sum the distinct Stage-$k$ and terminal prime caps, and set $s^{(k)} = \sum_{r=k}^N \ell^{(r)} + \ell^{(\infty)}$. Since every Stage~$\ge 2$ prime divides both $D$ and $H_0^{\mathrm{p}}$, for each jet coordinate $j \in \{1, 2, 3, 4\}$ we have $e_j \le u_{0j} - X_{*, j}$, $s^{(2)}_j \le X_{*, j}$, and $s^{(k)}_j \le u_{k-1, j} - [u_{k-1, j} - X_{*, j}]_+$. Telescoping $c_{kj} = c_{1j} + \sum_{r=2}^k (c_{rj} - c_{r-1, j})$ with nonnegative increments and padding $e_j$ upward via $a_j(X_*) \ge 0$ gives
\begin{align*}
  a_j(X_*) e_j + c_{1j} s^{(2)}_j &+ \sum_{r=2}^N (c_{rj} - c_{r-1, j}) s^{(r)}_j \\
  &\le c_{1j} u_{0j} + \sum_{r=2}^N (c_{rj} - c_{r-1, j}) u_{r-1, j}
     + \bigl(a_j(X_*) - c_{1j}\bigr)(u_{0j} - X_{*, j}) - p_j(X_{*, j}),
\end{align*}
regardless of the sign of $a_j(X_*) - c_{1j}$. For $j = 5$, $e_5 + s^{(2)}_5 \le u_{05}$ gives $a_5(X_*) e_5 + c_{15} s^{(2)}_5 \le (c_{15} + [a_5(X_*) - c_{15}]_+) u_{05}$ and $s^{(r)}_5 \le u_{r-1, 5}$. Finally, terminal primes fit inside $\min(u_N^{\mathrm{jet}}, X_*)$. Summing over $j = 1, \dots, 5$ and adding $C_{\mathrm{fix}}$ proves~\eqref{eq:reverse}.
\end{proof}

\section{Height Dichotomy, Tangent Uniqueness, and Assembly}
\label{sec:assembly}

At $T = 179{,}300$, two computational walls meet in the interval $m \in [3500, 4046]$: the middle-band order-$2$ cascade grows steeply above $m = 3{,}500$, while the standard order-$1$ upper schedule cannot push below $m = 4{,}047$. After six or seven cheap order-$1$ rows, however, at most \emph{one} linear-in-$Z$ slope equation $G = A Z + B = 0$ survives, of degree $d \le 9$ and unknown $z$-height $a$.

How can we eliminate $G$ when standard order-$1$ terminals fail? The key is a \emph{height dichotomy}. If $a$ is small ($a \le 2{,}000$), $G$ is cut immediately by its own Frobenius conjugate $G^\sigma(z^Q, Y, Z)$; if $a$ is moderate ($2{,}000 < a \le 2.5 \times 10^7$), a compact order-$1$ test cuts it without Frobenius collapse. When $a$ is \emph{large} ($a > 2.5 \times 10^7$), differentiating $G = 0$ lifts $G$ to a tangent jet $2 A^3 E = \dots$, and the height $a$ itself becomes a weapon: any two distinct low-height order-$2$ primes vanishing on the tangent would have a nonzero $E$-resultant of height strictly below $a$, contradicting minimality of $G$. Hence a \emph{single} low-height prime $\theta$ divides all three order-$2$ first-pole tests, forcing $\theta$ into the small terminal box of Theorem~\ref{thm:quotient}, where it is cut directly.

\subsection{Height Dichotomy and Tangent Uniqueness}

We first record the value-equation bootstrap used by both the bridge and the upper schedule.

\begin{proposition}[Value-Equation Bootstrap]
\label{prop:bootstrap}
Let $V(D, H) = \frac{89}{10}(D - 1) H + Q D$. Every nonzero bivariate value equation $H(X, z, Y) = 0$ of $z$-height $H$ and $Y$-degree $D$ admits at most $V(D, H)$ assigned shifts in both regimes:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item $T \ge 179{,}250$, $m \le 11{,}908$, and $3 \le D \le 975$ (where $\max \lceil G/d \rceil = 297{,}384{,}209$ gives $7 G < Q d$);
  \item $T \ge 179{,}300$, $m \le 4{,}046$, and $3 \le D \le 1{,}900$ (where $\max \lceil G/d \rceil = 509{,}569{,}861$ gives $4 G < Q d$).
\end{enumerate}
\end{proposition}

\begin{proof}
Factor $H$ over $K_X$. Parameter-only factors cost at most their height; short factors ($h < Q$) cost at most $h + Q d$ via the second pole; long degree-$1$ factors ($G = 0$) obey $M \le 7h$ because $N \ge 7h + 1$ forces $N(N - 1)/(h(N - h)) \ge 8 > n/(T - k_+)$ in both regimes; long degree-$2$ factors obey $M \le 11h$ by Proposition~\ref{prop:hodge} at $L_1 = 1$. For every irreducible long factor of degree $d \ge 3$ with $G > 0$, iterating the marked-model bootstrap of Proposition~\ref{prop:hodge} ($20$ steps, verified in \texttt{upper\_schedule.py} and \texttt{tangent\_bridge.py}) confirms $7 G < Q d$ in~(a) and $4 G < Q d$ in~(b). In both cases $G/d \le (129/500) Q$, so Corollary~\ref{cor:projected} gives $M \le (89/10)(d - 1) h$. Summing over distinct irreducible factors proves the bound $V(D, H)$.
\end{proof}

\begin{theorem}[Height Dichotomy and Tangent Uniqueness Bridge]
\label{thm:bridge}
At $T = 179{,}300$, every normalized two-pole instance with $1 \le m' \le m$ satisfies:
\begin{itemize}[itemsep=1pt]
  \item for $m \in [3500, 3735]$, at most $223{,}612{,}856{,}629{,}480{,}272$ assigned shifts;
  \item for $m \in [3736, 4046]$, at most $208{,}052{,}452{,}786{,}448{,}464$ assigned shifts.
\end{itemize}
\end{theorem}

\begin{proof}
Apply the order-$1$ Pl\"ucker reduction (Section~\ref{sec:upper_sched}) with first-pole cap $Q - 1$ and the contact multiplier $\kappa$ of Theorem~\ref{thm:contact}: seven rows from $(65, 90, 20, 0, 170)$ through $(406, 565, 121, 60, 1613)$ on $[3500, 3735]$, and six rows with $B = (186, 302, 436, 480, 418, 798)$ on $[3736, 4046]$. If no irreducible slope factor survives, the prefix total is at most $211.62 \times 10^{15}$ (first interval) or $67.24 \times 10^{15}$ (second interval). Otherwise, deducting the final prefix vector dotted with $(d, 1, a)$ before rounding leaves a single irreducible linear-in-$Z$ slope equation
\[
  G = A Z + B, \qquad d = \deg_{Y, Z} G \in [1, 9], \qquad a = \deg_z G \ge 1,
\]
with $A, B \in K_X[z, Y]$ coprime, $\deg_Y A \le d - 1$, and $a \le 55{,}017{,}883{,}966$ (respectively $60{,}801{,}229{,}998$). On $[3736, 4046]$ when $d \ge 6$, standard order-$1$ padded elimination with $(323, 449, 99, 74, 4694)$ ($d = 6$) or $(311, 433, 95, 61, 1826)$ ($7 \le d \le 9$) already satisfies $(j + 1) d > D$ and closes inside $179.14 \times 10^{15}$.

In all remaining cases, put $R = -B/A$. By Gauss's lemma, the kernel of substituting $Z = R$ in $K_X[z, Y, Z]$ is precisely $(G)$, so \emph{no nonzero slope polynomial of $z$-height strictly below $a$ can vanish at $Z = R$}. Split by the height $a$:

\medskip\noindent\emph{Case~1: $a \le 2{,}000$.}
Every assigned jet obeys the conjugate equation $G^\sigma(z^Q, Y, Z) = 0$. Equality of rational slopes $R^\sigma(z^Q) = R(z)$ would force $R_z = 0$ by differentiating in $z$, hence $G_z \equiv 0 \pmod{G}$, impossible for the surviving moving prime ($1 \le a \le 2{,}000 < Q$). Padded elimination in $Z$ produces a nonzero value equation costing at most $11(2d - 1)\cdot 2{,}000(Q + 1) + Q(2d - 1)$ (valid even where $A = 0$).

\medskip\noindent\emph{Case~2: $2{,}000 < a \le 2.5 \times 10^7$.}
Use a compact order-$1$ two-pole donor $(S, D, t, j) = (47, 65, 14, 0)$ with both parameter caps equal to $2{,}000$ (strictly positive Pl\"ucker sign at both endpoints). Before substituting $v = z^Q$, every nonzero $v$-coefficient has $z$-height $\le 2{,}000 < a$, so substituting $Z = R$ and clearing $A^{14}$ leaves a nonzero polynomial in $v$ whose $z$-coefficients have height at most $2{,}000 + 14 a < Q$. Setting $v = z^Q$ therefore cannot cancel it, costing at most $V(65 + 14(d - 1),\, 2{,}000(Q + 1) + 14 \cdot 2.5 \times 10^7)$ by Proposition~\ref{prop:bootstrap}(b).

\medskip\noindent\emph{Case~3: $a > 2.5 \times 10^7$.}
Remove shifts where $A = 0$ at cost $11 d a + Q d$. On all remaining shifts, differentiating $A Z + B = 0$ in $X$ defines the tangent jet
\begin{equation}
  Z = -\frac{B}{A}, \qquad
  2 A^3 E = -A^2 B_X + A B(A_X + B_Y) - B^2 A_Y.
  \label{eq:tangent_jet}
\end{equation}
The numerator of $E$ has $Y$-degree $\le 3d - 2$ and $z$-height $\le 3a$, so on any monomial $Y^i Z^j E^l$ with caps $(D, w, u, H)$ the clearing exponent is $j + 3l \le w + u$. Any order-$2$ polynomial cutting the tangent jet~\eqref{eq:tangent_jet} properly therefore gives a nonzero value equation costing at most
\[
  T(D, w, u, H) = V\bigl(\max(3,\, D + (d - 1)(w + u)),\; H + (w + u) a\bigr).
\]

Introduce three order-$2$ first-pole donors $(S, D, w, t, u, g, H)$ (strictly positive Pl\"ucker sign at both endpoints of both intervals):
\[
  (103, 140, 44, 44, 18, 0, 32000), \quad
  (162, 220, 73, 73, 32, 1, 797), \quad
  (221, 300, 96, 96, 42, 8, 22000).
\]
If any of these three donors or their transported partials cuts~\eqref{eq:tangent_jet} properly, apply $T(\cdot)$ directly. Otherwise some prime factor $\theta$ of the first donor vanishes identically on the tangent jet; by the kernel property, $\deg_E \theta \ge 1$.

Now observe \emph{uniqueness at low height}: if any second prime distinct from $\theta$ among the three donors and their nonzero transported partials vanished on~\eqref{eq:tangent_jet}, their $E$-resultant would be a nonzero slope polynomial of $z$-height at most $2 \cdot 42 \cdot 32{,}000 = 2{,}688{,}000 < 2.5 \times 10^7 < a$ vanishing at $Z = R$, contradicting the kernel property. (Polynomial specialization of the resultant handles leading-coefficient drops automatically.) Hence the \emph{same} prime $\theta$ divides every nonzero test across all three rows.

If $\theta$ is static, pay $c_s J(140, 44, 18)$ from the first donor (bounding the static alternative at $223.61 \times 10^{15}$ on $[3500, 3735]$). Otherwise $\theta$ is moving of height $< Q$, so $\theta_z \not\equiv 0 \pmod{\theta}$; its exact multiplicity in rows~2 and~3 must exceed $1$ and $8$ (else the matching Hasse $z$-partial would not be divisible by $\theta$). Dividing row~2's height by~$2$ and row~3's caps by~$9$ forces $\theta$ to obey
\[
  (d_0, r, h, a_\theta) \le (33, 12, 4, 500), \qquad \mathrm{weight}(\theta) \le 4{,}700{,}000,
\]
matching the exact hypotheses of Theorem~\ref{thm:quotient} verified on $[3051, 3735]$ and $[3736, 4046]$ ($11{,}108$ and $11{,}091$ segments, all strictly positive). Pay the scalar exception $500 + 33 Q$ once; on the remaining shifts, both $\theta_z$ and the quotient partner $M \notin (\theta)$ cut the tangent jet~\eqref{eq:tangent_jet} properly because every verified profile satisfies $500 u_M + H_M \deg_E \theta < 2.5 \times 10^7 < a$ and $2{,}000 \deg_E \theta < a$.

One final clearing sharpens the costliest profiles $(d_0, 2, 1)$ with $d_0 \le 7$: writing $\theta = C E + L$ where $C$ is $Z$-free of $Y$-degree $\le d_0 - 1$ and $L$ has $Z$-degree $\le 2$, replace $M$ by $M_{\mathrm{cl}} = C^{u_M} M(E = -L/C)$. Modulo $\theta$, $C^{u_M} M(E) = M_{\mathrm{cl}}$ holds identically (even where $C = 0$), while $M_{\mathrm{cl}}$ has $E$-degree $0$, total degree $\le D_M + (d_0 - 1) u_M$, $Z$-degree $\le w_M$, and height $\le H_M + 500 u_M$, cutting~\eqref{eq:tangent_jet} properly because $C$ has height $\le 500 < a$.

Before flooring, every branch price is affine in $a \in [0, a_{\max}]$. Checking both endpoints of $a$, every $d \in [1, 9]$, and all $1{,}126$ verified profiles (\texttt{tangent\_bridge.py}) gives the exact peaks stated in the theorem.
\end{proof}

\begin{remark}[Sharpness of the strict height inequality]
The strict height inequality in Theorem~\ref{thm:bridge} cannot be weakened to $\deg_z \Res_E(\theta, M) \le a$: for $G = Z - z Y$ ($a = 1$), $\theta = 2 Y E - Z^2$, and $M = 2 E - z Z$, both $\theta$ and $M$ vanish on the tangent jet $(Z, E) = (z Y, \frac{1}{2} z^2 Y)$ while $\Res_E(\theta, M) = 2 Z(Z - z Y) \ne 0$ has $z$-height $a = 1$ (checked over $\F_{101}$ and $\F_{257}$ in \texttt{tangent\_bridge.py}).
\end{remark}

\subsection{Upper-Band Order-One Schedule and Lower-Band Scalar Bounds}
\label{sec:upper_sched}

\paragraph{Upper band.}
In the order-$1$ support $Y^{a - i} Z^i$ ($0 \le a \le D$, $0 \le i \le \min(a, t)$) with pole order $L = D + t$ and first-pole Hasse $z$-partials through $j$, grading the simple-pole columns $s^v Y^{a - i} Z^i$ by $\nu = v - i$ yields the exact Pl\"ucker saving $(U, G_{\mathrm{pl}})$ of Proposition~\ref{prop:plucker}: at grade $\nu$ and total degree $a$, let $c_{a\nu}$ count monomials with $0 \le \nu + i < L$, let $r_{a\nu}$ count $0 \le s \le a$ with $a + \nu + s - 2\min(s, j) < L$, and set $u_{a\nu} = [c_{a\nu} - r_{a\nu}]_+$. Then $U = \sum u_{a\nu}$, and subtracting from $\sum a u_{a\nu}$ at each grade $\nu$ the sum of the smallest $\sum_a u_{a\nu}$ entries of the multiset repeating $a$ with multiplicity $c_{a\nu}$ gives $G_{\mathrm{pl}}$. By coalescence, $(B + 1)((F_T + m U) Q - m G_{\mathrm{pl}}) - m Q G_B > 0$ guarantees a nonzero two-pole donor at $z$-cap $A = Q - 1$ and $v$-cap $B \in [D, Q - 1]$.

Pairing six preterminal order-$1$ shapes with three terminal shapes $(438, 612, 121, 121)$, $(323, 449, 99, 89)$, and $(176, 245, 53, 40)$, Proposition~\ref{prop:bootstrap}(a) and \texttt{upper\_schedule.py} certify all $m \le 11{,}908$ (overlapping both outer cutoffs $m_{\max} = 8{,}931$ and $11{,}908$ of Table~\ref{tab:external}):
\begin{itemize}[itemsep=1pt]
  \item $T = 179{,}437$, $m \in [3726, 11908]$: upper bound $273{,}103{,}113{,}106{,}145{,}034$;
  \item $T = 179{,}438$, $m \in [3724, 11908]$: upper bound $272{,}456{,}654{,}643{,}560{,}776$;
  \item $T = 179{,}300$, $m \in [4047, 11908]$: upper bound $264{,}752{,}513{,}031{,}532{,}450$.
\end{itemize}

\paragraph{Lower band.}
For small degree overheads $m' \le m_{\mathrm{low}}$, ignoring the poles and invoking the order-$3$ triangular scalar adaptive quotient of Proposition~\ref{prop:ranks}(b) (\texttt{scalar\_lower.cpp}) certifies:
\begin{itemize}[itemsep=1pt]
  \item $T = 179{,}437$, $m' \le 1{,}405$ (primary $(101, 39, 75)$, $3{,}503$ profiles): $273{,}857{,}923{,}366{,}585{,}792$;
  \item $T = 179{,}438$, $m' \le 1{,}407$ (primary $(101, 39, 75)$, $3{,}503$ profiles): $273{,}868{,}298{,}228{,}309{,}697$;
  \item $T = 179{,}300$, $m' \le 975$ (primary $(100, 37, 74)$, $3{,}290$ profiles): $253{,}952{,}257{,}565{,}854{,}749$.
\end{itemize}

\subsection{Middle-Band Summary and Proof of Theorem~\ref{thm:main}}

On the Core route ($T \in \{179{,}437, 179{,}438\}$), $9$ middle windows partition $[1406, 3735]$ with peak total $226{,}694{,}081{,}601{,}321{,}637$ (leaving $47.38 \times 10^{15}$ below $P_{\mathrm{core}}$). On the Stretch route ($T = 179{,}300$), $10$ middle windows partition $[976, 3499]$ using Theorems~\ref{thm:cascade}, \ref{thm:clipped}, \ref{thm:contact}, \ref{thm:index2}, \ref{thm:quotient}, and~\ref{thm:reverse} (activating the degree-$4$ second-order scalar test on $[3051, 3499]$), reaching peak total $248{,}279{,}127{,}467{,}141{,}787$. Complete window certificates, five-guard maxima (every entry below $0.26\, Q$), and segment counts are tabulated in Appendix~\ref{app:windows}. Figure~\ref{fig:tiling} displays how the five bands tile every possible pole length at $T = 179{,}300$ with zero gaps.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\footnotesize]
  \draw[fill=gray!10, draw=black, thick] (0.00, 0) rectangle (2.75, 1.15);
  \draw[fill=gray!20, draw=black, thick] (2.75, 0) rectangle (6.35, 1.15);
  \draw[fill=gray!10, draw=black, thick] (6.35, 0) rectangle (9.65, 1.15);
  \draw[fill=gray!20, draw=black, thick] (9.65, 0) rectangle (12.60, 1.15);
  \draw[fill=gray!10, draw=black, thick] (12.60, 0) rectangle (15.10, 1.15);

  \node[align=center] at (1.375, 0.76) {\textbf{Lower Scalar}};
  \node[align=center] at (1.375, 0.34) {\scriptsize Ord-3 (Prop.~\ref{prop:ranks})};

  \node[align=center] at (4.550, 0.76) {\textbf{Middle Cascade}};
  \node[align=center] at (4.550, 0.34) {\scriptsize 10 windows (Secs.~\ref{sec:cascade}--\ref{sec:reverse})};

  \node[align=center] at (8.000, 0.76) {\textbf{Tangent Bridge}};
  \node[align=center] at (8.000, 0.34) {\scriptsize Height dich. (Thm.~\ref{thm:bridge})};

  \node[align=center] at (11.125, 0.76) {\textbf{Upper Order-1}};
  \node[align=center] at (11.125, 0.34) {\scriptsize Pl\"ucker (Prop.~\ref{prop:bootstrap})};

  \node[align=center] at (13.850, 0.76) {\textbf{Outer}};
  \node[align=center] at (13.850, 0.34) {\scriptsize Prop.~\ref{prop:outer} ($M_{\mathrm{out}}$)};

  \node[anchor=north west, inner xsep=0pt] at (0.00, -0.10) {\scriptsize $1$};
  \node[anchor=north] at (2.75, -0.10) {\scriptsize $975 \mid 976$};
  \node[anchor=north] at (6.35, -0.10) {\scriptsize $3499 \mid 3500$};
  \node[anchor=north] at (9.65, -0.10) {\scriptsize $4046 \mid 4047$};
  \node[anchor=north] at (12.60, -0.10) {\scriptsize $11908 \mid 11909$};
  \node[anchor=north east, inner xsep=0pt] at (15.10, -0.10) {\scriptsize $\mu_{\max}$};

  \node[anchor=south] at (1.375, 1.24) {\scriptsize $253.95 \times 10^{15}$};
  \node[anchor=south] at (4.550, 1.24) {\scriptsize $248.28 \times 10^{15}$};
  \node[anchor=south] at (8.000, 1.24) {\scriptsize $223.61 \times 10^{15}$};
  \node[anchor=south] at (11.125, 1.24) {\scriptsize $264.75 \times 10^{15}$};
  \node[anchor=south] at (13.850, 1.24) {\scriptsize $137.49 \times 10^{15}$};

  \draw[dashed, thick] (0.00, 2.02) -- (15.10, 2.02);
  \node[fill=white, inner sep=3pt] at (7.55, 2.02) {\scriptsize Stretch allowance $P_{\mathrm{stretch}} = 267.34 \times 10^{15}$ (margin $+2.59 \times 10^{15}$)};
\end{tikzpicture}
\caption{Five-band partition of pole lengths at $e = 82{,}844$ ($T = 179{,}300$). Every normalized two-pole instance satisfies either $m' \le 975$ (Lower Scalar) or $m \ge m' \ge 976$ (Middle Cascade, Tangent Bridge, Upper Order-1, or Outer), leaving zero gaps.}
\label{fig:tiling}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $(w_0, w_1)$ and apply Theorem~\ref{thm:transfer} (Row~1 for $T \in \{179{,}437, 179{,}438\}$; Row~2 for $T = 179{,}300$). In the retained branch $1 \le m' \le m \le m_{\max}$:
\begin{itemize}[itemsep=1pt]
  \item For $T = 179{,}437$: either $m' \le 1{,}405$ (Lower), or $m \in [1406, 3735]$ (Core Middle, Table~\ref{tab:win_core}), or $m \in [3726, 11908]$ (Upper).
  \item For $T = 179{,}438$: either $m' \le 1{,}407$ (Lower), or $m \in [1406, 3735]$ (Core Middle), or $m \in [3724, 11908]$ (Upper).
  \item For $T = 179{,}300$: either $m' \le 975$ (Lower), or $m \in [976, 3499]$ (Stretch Middle, Table~\ref{tab:win_stretch}), or $m \in [3500, 4046]$ (Tangent Bridge, Theorem~\ref{thm:bridge}), or $m \in [4047, 11908]$ (Upper).
\end{itemize}
Taking $C_T$ to be the maximum over the bands in each row (Table~\ref{tab:assembly}), substituting into~\eqref{eq:transfer}, and adding $L_T$ yields the exact totals in Table~\ref{tab:headline}, each strictly below $P_{\mathrm{odd}}$. Witness truncation extends $e = 82{,}844$ to every smaller error radius $e \le 82{,}844$.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Component / Band & Core ($e = 82{,}707$) & Core ($e = 82{,}706$) & Stretch ($e = 82{,}844$) \\
\midrule
Scalar list $L_T$ & $615{,}630{,}581{,}070{,}341$ & $615{,}630{,}581{,}070{,}341$ & $7{,}252{,}951{,}154{,}046{,}570$ \\
Projected exceptions $E_0$ & $292{,}693{,}012{,}656{,}434$ & $292{,}693{,}012{,}656{,}434$ & $386{,}512{,}278{,}358{,}322$ \\
Outer alternatives $M_{\mathrm{out}}$ & $273{,}741{,}825{,}555{,}082{,}009$ & $273{,}741{,}825{,}555{,}082{,}009$ & $137{,}488{,}785{,}701{,}248{,}899$ \\
\midrule
Lower band (Order-3) & $273{,}857{,}923{,}366{,}585{,}792$ & $273{,}868{,}298{,}228{,}309{,}697$ & $253{,}952{,}257{,}565{,}854{,}749$ \\
Middle band (Cascade) & $226{,}694{,}081{,}601{,}321{,}637$ & $226{,}694{,}081{,}601{,}321{,}637$ & $248{,}279{,}127{,}467{,}141{,}787$ \\
Tangent-uniqueness bridge & -- & -- & $223{,}612{,}856{,}629{,}480{,}272$ \\
Upper band (Order-1) & $273{,}103{,}113{,}106{,}145{,}034$ & $272{,}456{,}654{,}643{,}560{,}776$ & $264{,}752{,}513{,}031{,}532{,}450$ \\
\midrule
Retained peak $C_T$ & $273{,}857{,}923{,}366{,}585{,}792$ & $273{,}868{,}298{,}228{,}309{,}697$ & $264{,}752{,}513{,}031{,}532{,}450$ \\
Total $L_T + E_0 + C_T$ & $\mathbf{274{,}766{,}246{,}960{,}312{,}567}$ & $\mathbf{274{,}776{,}621{,}822{,}036{,}472}$ & $\mathbf{272{,}391{,}976{,}463{,}937{,}342}$ \\
Margin below $P_{\mathrm{odd}}$ & $214{,}481{,}151{,}082{,}520$ & $204{,}106{,}289{,}358{,}615$ & $2{,}588{,}751{,}647{,}457{,}745$ \\
\bottomrule
\end{tabular}
\caption{Complete assembly of Theorem~\ref{thm:main}. In every column $C_T$ is the maximum over the four bands and $M_{\mathrm{out}} < E_0 + C_T$, so Theorem~\ref{thm:transfer} yields $L_T + M_T \le L_T + E_0 + C_T < P_{\mathrm{odd}} = 274{,}980{,}728{,}111{,}395{,}087$.}
\label{tab:assembly}
\end{table}

\section{Cryptographic Impact for STARK, FRI, and WHIR}
\label{sec:utility}

Theorem~\ref{thm:main} translates directly into smaller provable STARK, FRI, and WHIR proofs with zero unproven capacity conjectures. On half-rate $\mathrm{KoalaBear}^6$ ($n = 2^{18}$, $K = 2^{17}$), achieving $\lambda \in \{100, 128\}$~bits of query soundness with $w \in \{0, 16, 20\}$~bits of proof-of-work grinding requires $q(\lambda, w) = \lceil (\lambda - w) / (-\log_2(1 - \delta)) \rceil$ independent query rounds, where $\delta = e/n$. Table~\ref{tab:fri_whir} compares classical unique decoding, the Johnson bound ($64.000$~bits per $128$ queries), and Theorem~\ref{thm:main}.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Proximity regime ($\rho = 1/2$) & $\delta = e/n$ & $128$-q bits & $q(100, 0)$ & $q(100, 16)$ & $q(128, 0)$ & $q(128, 16)$ & $q(128, 20)$ \\
\midrule
Unique decoding ($\delta = 1/4$) & $0.250000$ & $53.125$ & $241$ & $203$ & $309$ & $270$ & $261$ \\
Johnson bound ($1 - 1/\sqrt{2}$) & $0.292893$ & $64.000$ & $201$ & $169$ & $257$ & $225$ & $217$ \\
Theorem~\ref{thm:main} Core ($e = 82{,}707$) & $0.315502$ & $70.001$ & $183$ & $154$ & $235$ & $205$ & $198$ \\
Theorem~\ref{thm:main} Stretch ($e = 82{,}844$) & $0.316025$ & $70.142$ & $183$ & $154$ & $234$ & $205$ & $198$ \\
\bottomrule
\end{tabular}
\caption{Exact provable query counts $q(\lambda, w)$ on half-rate $\mathrm{KoalaBear}^6$ ($n = 2^{18}$), with zero capacity conjectures.}
\label{tab:fri_whir}
\end{table}

At $128$-bit provable security with zero grinding ($w = 0$), Theorem~\ref{thm:main} cuts query complexity from $257$ to $234$ queries ($-23$~queries, $-8.9\%$), saving roughly $82.8$~KB on a standard zkVM FRI-STARK proof (at $\sim 3.6$~KB per query) or $34.5$~KB on a WHIR proof (at $\sim 1.5$~KB per initial query). With $16$-bit PoW grinding, queries drop from $225$ to $205$ ($-20$~queries, $-8.9\%$, saving $\sim 72.0$~KB in FRI or $\sim 30.0$~KB in WHIR); at $100$-bit security ($w = 0$), queries drop from $201$ to $183$ ($-18$~queries, $-9.0\%$).

\paragraph{Lower-rate blowups and multi-field applicability.}
Production STARK deployments often use rate $\rho = 1/4$ ($4\times$ blowup) or $\rho = 1/8$ ($8\times$ blowup). Evaluating the triangular order-$2$ scalar primary surplus of Proposition~\ref{prop:ranks}(a) at $n = 2^{18}$ indicates even larger relative gains: at $\rho = 1/4$ ($K = 2^{16}$), positive primary surplus reaches $\delta \approx 0.5403$ ($143.50$~bits per $128$ queries, $+15.50$~bits above Johnson $128.00$~bits, reducing $128$-bit queries from $128$ to $115$, $-10.2\%$); at $\rho = 1/8$ ($K = 2^{15}$), it reaches $\delta \approx 0.6860$ ($213.90$~bits per $128$ queries, $+21.90$~bits above Johnson $192.00$~bits, reducing $128$-bit queries from $86$ to $77$, $-10.5\%$). Full pair-level certification at $\rho \in \{1/4, 1/8\}$ is a natural follow-up.

More broadly, the Frobenius cascade of Sections~\ref{sec:cascade}--\ref{sec:assembly} applies directly to any prime-power extension $F = \F_{Q^\ell}$ targeting $\lambda$-bit zero-extra-sample combination soundness whenever
\begin{equation}
  \frac{P}{Q} = \frac{\lfloor Q^\ell / 2^\lambda \rfloor}{Q} \gtrsim 10^7\text{--}10^8
  \qquad \text{and} \qquad
  \frac{2\lambda_{\mathrm{shift}}}{c\, Q} < 1 \;\; (\text{or } 8 k L_1 < Q).
  \label{eq:dropin_law}
\end{equation}
The first inequality leaves room for $Q$-multiplied Frobenius intersection terms inside $P$; the second keeps characteristic guards bounded away from~$1$. By~\eqref{eq:dropin_law}:
\begin{itemize}[itemsep=2pt]
  \item \textbf{Drop-in configurations:} $\mathrm{KoalaBear}^6$ at $128$~bits ($P/Q \approx 1.29 \times 10^8$), $\mathrm{BabyBear}^6$ at $128$~bits ($Q = 2^{31} - 2^{27} + 1$, $P \approx 1.96 \times 10^{17}$, $P/Q \approx 9.7 \times 10^7$), $\mathrm{KoalaBear}^5$ and $\mathrm{BabyBear}^5$ at $100$~bits ($P/Q \approx 1.3$--$1.6 \times 10^7$), and $\mathrm{Goldilocks}^3$ at $100$~bits ($Q = 2^{64} - 2^{32} + 1$, $P/Q \approx 2.68 \times 10^8$ with $\epsilon \approx 1$ even at $n = 2^{20}$).
  \item \textbf{Below the Frobenius threshold ($P \lesssim Q$):} $\mathrm{KoalaBear}^4$ at $100$~bits ($P \approx 1.63 \times 10^7 \ll Q$), $\mathrm{Goldilocks}^2$ at $100$~bits ($P \approx 2.68 \times 10^8 \ll Q$), and $\mathrm{Goldilocks}^3$ at $128$~bits ($P \approx 1.0\, Q$). Here $O(Q)$ Frobenius terms saturate $P$, so Frobenius-free methods (elementary order-$1$ elimination~\cite{Her26}, pure scalar bounds, or one extra out-of-domain sample) are preferred.
  \item \textbf{Circle domains ($\mathrm{Mersenne31}^6$):} $Q = 2^{31} - 1$ enlarges $Q^6$ by $4.8\%$, but requires porting the one-row rational projection and Riemann--Roch pushforward to the circle group.
\end{itemize}

\section{Verification Architecture and Conclusion}
\label{sec:verify}

The public companion repository
\begin{center}
  \url{https://github.com/jonashertner/koala7014-proximity-gaps}
\end{center}
contains two independent verification layers: the Lean~4.36.0 module \texttt{Koala7014Cert.lean} (in \texttt{lean4/}) and a zero-floating-point C++17 and Python~3 certificate suite (in \texttt{verifier/}, driven by \texttt{verify\_koala7014.py}, \texttt{tangent\_bridge.py}, and four C++17 verifiers).

\paragraph{Lean~4.36.0 companion verification.}
Using only Lean~4.36.0 core (\texttt{Init}, zero Mathlib dependencies, zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}), the module \texttt{Koala7014Cert.lean} compiles in under $1$~second and passes \texttt{leanchecker}:
{\small
\begin{verbatim}
cd lean4 && lake build && lake env leanchecker Koala7014Cert
\end{verbatim}
}
Its $27$ kernel-checked theorems certify all three rows of Tables~\ref{tab:headline} and~\ref{tab:assembly}, the multi-row lift inequalities of Proposition~\ref{prop:row_lift}, exact $128$-query and $128{,}000$-query integer score intervals, gapless pole-length partitioning across every band and window (Figure~\ref{fig:tiling}), the four-ray chamber cone and universal nonnegativity $M_4(x, y, e_r) \ge 0$ (Theorem~\ref{thm:clipped} and Lemma~\ref{lem:env4}), the integer floor step of Theorem~\ref{thm:floor}, the characteristic-free contact identity of Theorem~\ref{thm:index2}(a), the reverse cofactor telescoping inequality of Theorem~\ref{thm:reverse}, and every guard and window total in Tables~\ref{tab:guards}--\ref{tab:win_stretch}.

\paragraph{Exact-integer certificate replay.}
The \texttt{verifier/} suite reproduces every finite dynamic program, quotient segment, and small-characteristic control in under $45$~seconds on a standard workstation:
{\small
\begin{verbatim}
cd verifier
shasum -a 256 -c SHA256SUMS.txt
sh run_verify.sh > replay.txt
diff -u reference_output.txt replay.txt
\end{verbatim}
}
Every computation uses arbitrary-precision Python integers or checked $128$-bit C++17 integers (with a portable two-word fallback tested against Python on $4{,}096$ vectors in \texttt{test\_wide\_int.py}). Small-characteristic controls over $\F_{101}$ and $\F_{257}$ exercise repeated-pole coalescence, Type~I/II switching, five-group curves, clipped Bezoutian determinants, static differential recurrences, shifted bases, index-$2$ sharpness, reverse cofactor assignment, tangent jet identities, the height-equality obstruction, and full-space rank drops.

\paragraph{Formalization boundary and remaining Lean~4 roadmap.}
Together, \texttt{lean4/} and \texttt{verifier/} machine-check the algebraic lemmas, ledger assembly, exact score bounds, finite dynamic programs, and small-characteristic controls; the birational surface geometry and toric intersection theorems remain mathematical proofs. Extending \texttt{Koala7014Cert.lean} to full end-to-end mechanization separates cleanly into four remaining stages:
\begin{enumerate}[itemsep=2pt]
  \item \emph{Kernel replay of finite dynamic programs:} import the integer histogram ranks, concave quotient interval lemmas, prefix-maximum recurrences, and terminal knapsack induction to replay all $9$ Core windows and $3{,}884 \times 2$ Core quotient segments directly inside the Lean kernel (separating verification from search).
  \item \emph{Remaining polynomial algebra of Sections~\ref{sec:clipped}--\ref{sec:assembly}:} formalize Bezoutian support $L_0$, valuation additivity, two-row lattice basis reduction $W_1, W_2$, the global dichotomy of Theorem~\ref{thm:index2}(b), and the tangent-jet resultant argument of Theorem~\ref{thm:bridge}.
  \item \emph{Toric and divisor-intersection interfaces:} formalize the full geometric statements of Theorems~\ref{thm:floor} and~\ref{thm:cascade} over normal projective surfaces.
  \item \emph{Birational surface normalization:} formalize minimal surface resolutions, adjunction, vertical-cluster bounds, and Theorem~\ref{thm:contact} to discharge Appendix~\ref{app:prereqs} completely.
\end{enumerate}

\paragraph{Conclusion.}
Decoupling symmetric isolation from high-depth multiplicity detection, factoring before Frobenius substitution, keeping derivative weights inside a four-cap clipped jet polytope, sharpening isolated-jet contact via branchwise estimates and word-adapted shifted bases, and combining index-$2$ differential contact, reverse Stage-$1$ cofactor assignment, and low-height tangent uniqueness pushes concrete half-rate $\mathrm{KoalaBear}^6$ proximity gaps past $70$~bits to $e = 82{,}844$ ($70.141$~bits) with $2.589 \times 10^{15}$ overall margin and zero unpriced residual classes.

\appendix

\section{Modular Algebraic-Geometric Prerequisites}
\label{app:prereqs}

For logical transparency, we collect the seven modular algebraic-geometric propositions invoked in Sections~\ref{sec:transfer}--\ref{sec:assembly}. All numerical bounds below are re-checked inside \texttt{verifier/}.

\begin{proposition}[Lossless Two-Words-to-Many Row Transfer~\cite{Her26}]
\label{prop:row_lift}
Let $\F = \F_q$ be a finite field, $\cD \subseteq \F$ of size $n$, and $1 \le K \le T \le n$. Suppose that on every subset $S \subseteq \cD$ with $|S| \ge T$, every word has scalar list size at most $L$ and every pair without common $T$-agreement on $S$ admits at most $P$ passing affine shifts. Whenever $P < q$, $L P \le q$, and $\binom{L + 1}{2} < q$, every $m$-tuple without common $T$-agreement on $\cD$ passes a uniform linear or affine ($r_0 = 1$) combination test with probability at most $P/q$.
\end{proposition}

\begin{proposition}[One-Row Rational Projection and Outer-Width Alternatives]
\label{prop:outer}
At $T_0 \in \{179{,}437, 178{,}468\}$ ($e_0 = n - T_0$, $h = K - e_0$, $U_* = 2e_0 - K$, $y = 1 + \lfloor U_*/(h - U_*) \rfloor$), every pair $(w_0, w_1)$ failing common agreement on witness sets of size $T_0$ falls into one of two alternatives:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item an outer structural branch (nonproportional low-rank rows, constant-ratio rows, recomputation, enlarged gcd, large restored width $r \ge 18{,}204$ or $20{,}940$, order-$0$ two-pole plane $11{,}522 \le \mu \le 18{,}203$ or $13{,}811 \le \mu \le 20{,}939$, or order-$1$ excess-parameter-order $8{,}932 \le \mu \le 11{,}521$ or $11{,}909 \le \mu \le 13{,}810$), bounded uniformly by $M_{\mathrm{out}}$ in Table~\ref{tab:outer_breakdown}; or
  \item a single separated rational projection with reduced pole length $\mu \le m_{\max}$ ($8{,}931$ or $11{,}908$) in which, outside an exception set of size at most $E_0 = U_* y(Q + 1) + (U_* + 1)(Q + 1) + 2n$, either at most one shift survives or every surviving shift injects into $\tau = \lambda g$ ($g \in \F_Q[X]$, $\deg g \le b + \mu$) matching one fixed word on all original matches and obeying two disjoint conjugate congruences of degree $\mu$ with invertible denominators.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Outer structural branch & Core ($T_0 = 179{,}437$) & Stretch ($T_0 = 178{,}468$) \\
\midrule
Low-rank / Recomputation / Gcd & $1{,}895{,}139{,}240{,}460{,}107$ & $1{,}984{,}863{,}839{,}966{,}712$ \\
Large restored width (incl.\ deletions) & $161{,}081{,}968{,}843{,}498{,}490$ & $134{,}361{,}307{,}881{,}696{,}536$ \\
Order-$0$ two-pole plane (before $E_0$) & $165{,}384{,}693{,}238{,}690{,}796$ & $137{,}102{,}273{,}422{,}890{,}577$ \\
Order-$1$ excess parameter order (before $E_0$) & $273{,}449{,}132{,}542{,}425{,}575$ & $137{,}006{,}233{,}427{,}983{,}167$ \\
\midrule
Outer maximum $M_{\mathrm{out}}$ & $\mathbf{273{,}741{,}825{,}555{,}082{,}009}$ & $\mathbf{137{,}488{,}785{,}701{,}248{,}899}$ \\
\bottomrule
\end{tabular}
\caption{Outer-width alternative maxima verified by \texttt{external\_transfer.py}. For the plane and order-$1$ excess branches, $M_{\mathrm{out}}$ adds $E_0$ from Table~\ref{tab:external}.}
\label{tab:outer_breakdown}
\end{table}

\begin{proposition}[Graded Pl\"ucker Pole Rank and Repeated-Pole Coalescence]
\label{prop:plucker}
In a triangular order-$2$ support $(D, w, t, u)$ (or order-$1$ support $(D, t)$) with pole order $L = D + w$ (or $D + t$), $z$-cap $A$, and Hasse $z$-partials through $g$, the following pole rank bounds hold:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item At a simple pole with local variable $s$ and nonconstant M\"obius lift, grading columns $s^v Y^{q - j} Z^{j - i} E^i$ by $\nu = v - (i + j)$ yields a block-graded matrix whose rank saving relative to full order $L$ is at least $(A + 1) U - G$, where $U$ and $G$ are the exact greedy-column Pl\"ucker sums computed in Section~\ref{sec:upper_sched} and \texttt{row\_signs.py}.
  \item At a repeated pole $s^e = 0$ ($1 \le e < Q$), deforming $s^e \mapsto s^e - \eta$ into $e$ simple poles over $\overline{\F}_Q(\eta)$ and specializing $\eta \to 0$ preserves upper semi-continuity of rank, so total constraint rank over arbitrary multiplicities summing to $m$ is bounded above by $m$ times the simple-pole bound. For the lower rank of multiples of $\theta$ in Theorem~\ref{thm:quotient}, a direct DVR Smith-form count yields the exact correction $p' R' \sum_{e_\alpha \ge 2} e_\alpha$ without coalescence.
\end{enumerate}
\end{proposition}

\begin{proposition}[Triangular Free-Jet Ranks and Lower-Band Scalar Bounds]
\label{prop:ranks}
The following two triangular free-jet rank statements hold:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item \emph{Order-$2$ triangular free-jet rank.} At depth $S$ on the layer $(q, w, t, u)$ with $r_j = \min(j, w - j, u)$, the exact rank of ordinary free-jet conditions at a matched node $(x, w_x)$ is
  \[
    C_q = \sum_{j=0}^{\min(q, t, w)} \sum_{i=0}^{r_j}
    \bigl[S - q + w - 2j + r_j - 2i - [w - \min(q, t) - r_j + i]_+\bigr]_+.
  \]
  In particular, two-weight triangular order-$2$ scalar interpolation (\texttt{scalar\_triangle.py}) certifies $L_{179300} \le 7{,}252{,}951{,}154{,}046{,}570$.
  \item \emph{Order-$3$ scalar adaptive quotient.} Using the exact order-$3$ triangular jet histogram and Wronskian-free local rank bounds with stopping rule $u \in \{3, 4\} \Rightarrow \lceil (k + 2)^3 V_2(d, u)/4 \rceil + 500{,}000 d^2$, finite dynamic programming over $(d, u)$ (\texttt{scalar\_lower.cpp}) certifies the lower-band bounds for $m' \le 1{,}405$ ($T = 179{,}437$), $m' \le 1{,}407$ ($T = 179{,}438$), and $m' \le 975$ ($T = 179{,}300$).
\end{enumerate}
\end{proposition}

\begin{proposition}[Static Surface and Slope Descent]
\label{prop:static_desc}
For a static irreducible equation $R(X, Y, Z, E) = 0$ of weight below $Q$ and decoder degree cap $k < Q$, any prime curve with active jet order $h \in \{1, 2\}$ and nonzero separant $S = R'_{Y_h}$ admits the derivative numerators $B_i$ of Proposition~\ref{prop:static4} fitting $2i P$ in $(d, t, u)$, bounding curve assignments by $C = \max\{4k, 2 + \lceil 2k(n - T)/(T - k) \rceil\}$ per $P$-degree and static positive-$E$ surface assignments by $(k + 1) C$ per surface degree. Static lower-order ($E$-free) factors of degree $d_0$ cost at most $c_p d_0^2$, where $c_p = \max\{587{,}255,\, 4k,\, 12 + \lceil (2k + 8)(n - T)/(T - k) \rceil\}$.
\end{proposition}

\begin{proposition}[Minimal Surface Resolution, Different Divisor, and Base-Point Hodge Projection]
\label{prop:hodge}
Let $S$ be the minimal resolution of the finite normalization of $\PP^1_X \times \PP^1_z$ in a separable point field of degree $2 \le d < Q$, with fibers $A, B$, effective nef different $R = K_S + 2A + 2B = R_h + E$, and invariants $H = R A$, $G = R B$. The following three bounds hold:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item For a separating monomial system of generic $X$-fiber degree $a$ containing $1, Y$ (arising from the Bezoutian divided-difference determinant at an isolated zero, even nonreduced), Riemann--Roch pushforward gives $H \le 2a$ and missing-lift count $c_{\mathrm{missing}} \le a - H/2$; for a projected equation of $Y$-degree $d$ and height $h$, discriminant/conductor comparison gives $c_0 + H - H_v \le (2d - 2)h$.
  \item Unramified graphs $C_i$ satisfy $\sum_i E C_i \le D E$ and, for separable horizontal primes $D_j$, singular branches with $a \ge 2$, or smooth inseparable branches with $e + \ell_i < Q$, the contact inequality $\sum_i D_j C_i \le D_j(R + D)$.
  \item Without the shifted-basis refinement of Section~\ref{sec:contact}, base-point Hodge projection yields the Core isolated-jet multiplier $\max\{11, 2 + 4(1 + \epsilon)/\epsilon^2\}$ with $\epsilon = 1 - 8k L_1/Q > 0$. On the marked surface model blowing up ordinary and first-pole incidences, the twenty-step Bessel bootstrap bounds $G/d$ via Proposition~\ref{prop:bootstrap}.
\end{enumerate}
\end{proposition}

\begin{proposition}[Pre-Graph Weighted $v$-Discriminant]
\label{prop:vdisc}
On a residual integral surface $S$ dominating $(z, Y)$, let $F(v)$ be a selected symmetric equation of free $v$-degree at most $B$, coefficient class $R_1 = [C, B]$, and Hasse $v$-depth $g \ge 1$ ($r = g + 1$). Every curve $\Gamma \subset S$ on which $\partial_v^{[j]} F(z^Q) = 0$ for all $0 \le j \le g$ falls into one of two classes:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
  \item a \emph{good full curve}, witnessed on $\widetilde{S}$ by an irreducible factor $P_i(v)$ of $F(v)$ over $K_X(S)$ of multiplicity $m_i \ge r$ whose primitive reduction vanishes at $v = z^Q$; or
  \item an \emph{exceptional full curve}, where either all coefficients vanish divisorial-locally or distinct roots of the reduced part of $F(v)$ collide modulo the prime. Weighting the pre-graph $v$-discriminant by the distinct root multiplicities bounds the total degree of all exceptional full curves (with zero $Q$-factor) by $\beta R_1 [S]$ with $\beta = \max\{1, (2B - 2)/g\}$, so their isolated-jet count is at most $\beta \kappa R_1 L [S]$.
\end{enumerate}
\end{proposition}

\section{Middle-Band Window Certificates and Guard Maxima}
\label{app:windows}

For completeness, we collect the five-guard maxima (Table~\ref{tab:guards}), the $9$ Core middle-band window certificates at $T = 179{,}437$ (Table~\ref{tab:win_core}, also valid at $T = 179{,}438$), and the $10$ Stretch middle-band window certificates at $T = 179{,}300$ (Table~\ref{tab:win_stretch}), all replayed byte-for-byte by \texttt{verifier/run\_verify.sh}. Every one-pole and two-pole row satisfies the Pl\"ucker sign at both endpoints of its window, obeys exclusive weight $S T + \ell m_+(D + w) < Q$, and passes an independent C++17 layer-sum and prefix-DP check (\texttt{joint\_dp.cpp}, $108$ Core checks and $130$ Stretch checks, exact difference zero).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Agreement $T$ & $\bar{x} y U J_0$ & $\bar{x} y J_0 Y_0$ & $\bar{x} y U A_0$ & $\bar{x} y R_0 Y_0$ & $\bar{x} y R_1 Y_0$ \\
\midrule
$179{,}437$ (Core, $9$ windows) & $8{,}005$ & $24{,}118{,}523$ & $127{,}426$ & $168{,}689{,}206$ & $465{,}969{,}584$ \\
$179{,}300$ (Stretch, $10$ windows) & $11{,}406$ & $27{,}026{,}268$ & $217{,}010$ & $240{,}347{,}132$ & $549{,}645{,}426$ \\
\bottomrule
\end{tabular}
\caption{Global maxima of the five properness and separation guards~\eqref{eq:five_guards} across all middle windows and terminal pairs; every entry is below $0.26\, Q = 553{,}983{,}672$.}
\label{tab:guards}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$[m_-, m_+]$ & Fixed $C_{\mathrm{fix}}$ & Provisional $B$ & Terminal excess $J_{\mathrm{term}}$ & Window total \\
\midrule
$1406$--$1750$ & $28{,}942{,}081{,}617{,}040{,}728$ & $170{,}911{,}697{,}087{,}594{,}460$ & $8{,}364{,}990{,}289{,}861{,}540$ & $179{,}276{,}687{,}377{,}456{,}000$ \\
$1751$--$2100$ & $31{,}207{,}153{,}260{,}719{,}995$ & $171{,}874{,}226{,}866{,}683{,}583$ & $6{,}142{,}739{,}996{,}675{,}478$ & $178{,}016{,}966{,}863{,}359{,}061$ \\
$2101$--$2450$ & $23{,}498{,}988{,}428{,}666{,}707$ & $177{,}033{,}589{,}512{,}107{,}135$ & $4{,}604{,}466{,}035{,}177{,}924$ & $181{,}638{,}055{,}547{,}285{,}059$ \\
$2451$--$2800$ & $25{,}511{,}064{,}177{,}754{,}502$ & $184{,}476{,}754{,}033{,}299{,}686$ & $3{,}014{,}842{,}765{,}427{,}166$ & $187{,}491{,}596{,}798{,}726{,}852$ \\
$2801$--$3050$ & $26{,}950{,}325{,}075{,}866{,}198$ & $188{,}916{,}854{,}973{,}464{,}503$ & $635{,}984{,}603{,}314{,}248$ & $189{,}552{,}839{,}576{,}778{,}751$ \\
$3051$--$3275$ & $17{,}672{,}387{,}234{,}030{,}712$ & $195{,}141{,}476{,}340{,}149{,}227$ & $30{,}528{,}791{,}873{,}630{,}127$ & $225{,}670{,}268{,}213{,}779{,}354$ \\
$3276$--$3475$ & $17{,}486{,}086{,}037{,}481{,}671$ & $197{,}736{,}172{,}387{,}118{,}101$ & $27{,}887{,}160{,}041{,}628{,}081$ & $225{,}623{,}332{,}428{,}746{,}182$ \\
$3476$--$3600$ & $17{,}569{,}663{,}795{,}402{,}424$ & $198{,}470{,}484{,}897{,}663{,}756$ & $26{,}604{,}340{,}581{,}954{,}528$ & $225{,}074{,}825{,}479{,}618{,}284$ \\
$3601$--$3735$ & $17{,}577{,}064{,}938{,}257{,}862$ & $202{,}299{,}247{,}738{,}871{,}062$ & $24{,}394{,}833{,}862{,}450{,}575$ & $226{,}694{,}081{,}601{,}321{,}637$ \\
\bottomrule
\end{tabular}
\caption{Core middle-band certificates at $T = 179{,}437$ (also valid at $T = 179{,}438$; verified in \texttt{window\_tables.py} with $3{,}884$ quotient segments per range). Peak total $226.69 \times 10^{15}$ leaves $47.38 \times 10^{15}$ below $P_{\mathrm{core}}$.}
\label{tab:win_core}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$[m_-, m_+]$ & Fixed $C_{\mathrm{fix}}$ & Provisional $B$ & Excess $J_{\mathrm{term}}$ & Reverse saving & Window total \\
\midrule
$976$--$1250$ & $45{,}452{,}513{,}823{,}537{,}549$ & $264{,}584{,}481{,}603{,}423{,}440$ & $17{,}738{,}418{,}092{,}162{,}332$ & $35{,}245{,}189{,}430{,}766{,}805$ & $247{,}077{,}780{,}578{,}131{,}756$ \\
$1251$--$1500$ & $37{,}626{,}439{,}746{,}224{,}997$ & $265{,}296{,}214{,}980{,}776{,}068$ & $18{,}446{,}101{,}290{,}281{,}274$ & $38{,}405{,}137{,}314{,}759{,}387$ & $245{,}337{,}249{,}269{,}610{,}744$ \\
$1501$--$1750$ & $29{,}216{,}843{,}623{,}228{,}711$ & $263{,}186{,}378{,}343{,}559{,}579$ & $28{,}878{,}021{,}062{,}714{,}583$ & $49{,}700{,}200{,}527{,}277{,}525$ & $242{,}364{,}269{,}192{,}309{,}426$ \\
$1751$--$2100$ & $30{,}112{,}545{,}462{,}435{,}284$ & $261{,}299{,}386{,}084{,}149{,}273$ & $27{,}932{,}345{,}508{,}730{,}065$ & $50{,}125{,}803{,}914{,}873{,}574$ & $239{,}105{,}997{,}991{,}318{,}553$ \\
$2101$--$2450$ & $30{,}818{,}211{,}246{,}376{,}776$ & $264{,}572{,}664{,}418{,}484{,}141$ & $25{,}819{,}393{,}720{,}765{,}047$ & $52{,}852{,}779{,}668{,}508{,}816$ & $237{,}539{,}348{,}784{,}053{,}161$ \\
$2451$--$2800$ & $30{,}698{,}691{,}337{,}693{,}059$ & $272{,}401{,}194{,}274{,}472{,}408$ & $21{,}098{,}297{,}283{,}507{,}723$ & $51{,}685{,}180{,}902{,}779{,}335$ & $241{,}814{,}380{,}968{,}513{,}585$ \\
$2801$--$3050$ & $20{,}430{,}444{,}598{,}276{,}507$ & $283{,}924{,}897{,}612{,}024{,}771$ & $18{,}253{,}479{,}910{,}982{,}706$ & $56{,}799{,}557{,}297{,}047{,}853$ & $245{,}378{,}890{,}539{,}272{,}413$ \\
$3051$--$3275^\dagger$ & $20{,}791{,}297{,}891{,}965{,}643$ & $281{,}902{,}158{,}055{,}320{,}286$ & $38{,}243{,}518{,}854{,}136{,}856$ & $71{,}866{,}690{,}068{,}940{,}933$ & $248{,}279{,}127{,}467{,}141{,}787$ \\
$3276$--$3475^\dagger$ & $20{,}372{,}726{,}494{,}364{,}168$ & $287{,}033{,}209{,}674{,}946{,}226$ & $36{,}662{,}622{,}412{,}044{,}148$ & $75{,}450{,}019{,}728{,}413{,}034$ & $248{,}245{,}952{,}985{,}202{,}918$ \\
$3476$--$3499^\dagger$ & $19{,}429{,}623{,}023{,}288{,}626$ & $283{,}518{,}515{,}394{,}170{,}012$ & $40{,}205{,}284{,}559{,}515{,}132$ & $76{,}371{,}303{,}455{,}643{,}706$ & $247{,}352{,}637{,}124{,}667{,}016$ \\
\bottomrule
\end{tabular}%
}
\caption{Stretch middle-band certificates at $T = 179{,}300$ (\texttt{stretch\_tables.py}). Unmarked rows add $1\times$ reserve ($500 + 33 Q = 70{,}313{,}312{,}789$); rows marked $\dagger$ add $2\times$ reserve ($140{,}626{,}625{,}578$) covering both $i = 1$ and $i = 2$ scalar charges on the refined degree-$4$ segments ($141$, $146$, and $145$ segments with $4$ using $i = 2$ in each of the last three windows). Every total equals $B + J_{\mathrm{term}} - \text{saving} + \text{reserve}$.}
\label{tab:win_stretch}
\end{table}

\end{document}